\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}

\usepackage{xcolor}
\usepackage{enumitem}

\usepackage[round,authoryear]{natbib}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\hypersetup{
  pdftitle={The density of sums of distinct divisors: exact targets and shortfalls},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}

\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}

\newaliascnt{example}{theorem}

\aliascntresetthe{example}

\newcommand{\Z}{\mathbb Z}

\newcommand{\Sp}{\mathcal S}

\newcommand{\E}{\mathbb E}

\newcommand{\Prob}{\mathbb P}
\newcommand{\Div}{\mathcal D}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\dens}{dens}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\lcm}{lcm}
\title{The density of sums of distinct divisors:\\ exact targets and shortfalls}
\author{Mark Kim\thanks{\small{Corresponding author e-mail: m7db@mail.ru}}\\\small{Independent researcher}\\[0.5ex]}
\date{December 29, 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $d_t$ be the natural density of integers $n$ for which $t$ is a
sum of distinct positive divisors of $n$. I prove that
\[
 d_t\asymp(\log t)^{-\delta}(\log\log t)^{-3/2},
 \qquad \delta=1-\frac{1+\log\log 2}{\log 2}.
\]
The lower bound persists if $n$ is squarefree, avoids any prescribed
finite set of primes and represents every integer in $[\lambda t,t]$,
where $0<\lambda<1$ is fixed. At the same order of density, a divisor
sum can approach $t$ to within $t^\beta$ from below while all sums
miss the interval of radius $t^\alpha$ about $t$, for any fixed
$\alpha<\beta<1$ sufficiently close to one. I also give two-sided tail estimates for the number of divisors
in $(at,t]$, $0<a<1$, for multiplicities up to
$\exp(B\sqrt{\log\log t})$ with $B$ fixed. For a fixed relative
window I obtain a continuous periodic leading profile from a joint
limit for divisor counts. The shortfall estimate shows why shrinking
that window after taking the limit does not give the leading factor
for exact representation.
\end{abstract}



\section{Introduction}

For an integer $n\ge1$ put
\[
 \Div(n)=\{d\ge1:d\mid n\},\qquad
 \Sp(n)=\left\{\sum_{d\in E}d:E\subseteq\Div(n)\right\}.
\]
For a positive integer $t$, let $d_t=\dens\{n:t\in\Sp(n)\}$,
where $\dens$ denotes natural density. The condition is periodic
modulo $\lcm(1,\ldots,t)$. I use natural logarithms and write
\[
 X=\log t,\quad K=\log X,\quad \ell=\log 2,\quad
 \delta=1-\frac{1+\log \ell}{\ell}=0.086071\ldots,\qquad
 A(t)=X^\delta K^{3/2}.
\]

\citet[p.~130, (33)]{E} asked whether $d_t\sim c_1/(\log t)^{c_2}$
for positive constants $c_1,c_2$. \citet{KK} refuted this prediction:
they obtained the lower limit $\delta$ for $(-\log d_t)/\log\log t$
and proved $(\log t)^\delta d_t\to0$. \citet[Theorems~2 and 3]{H}
gave explicit estimates including
$d_t\ll X^{-\delta}K^{\delta-3/2}$. The first question here is the
order of $d_t$ for \emph{every} sufficiently large target.

\begin{theorem}\label{main}
For fixed $0<\lambda\le1$ and fixed integer $F\ge1$,
\begin{equation}\label{eq:sharp}
 \dens\{n:\mu^2(n)=1,\ (n,F)=1,\
       [\lambda t,t]\cap\Z\subseteq\Sp(n)\}
 \asymp_{\lambda,F} d_t\asymp A(t)^{-1}.
\end{equation}
Here $\mu$ is the M\"obius function. The representing subsets may
depend on the target.
\end{theorem}

In particular
\[
 -\log d_t=\delta\log\log t+\tfrac32\log\log\log t+O(1).
\]
The order in \eqref{eq:sharp} is also that of the density of integers
with a divisor in $(t/2,t]$ by \citet[Theorem~1]{F}. A single divisor
in that interval does not by itself give a representation of $t$.
Conversely a representation need not use any such divisor.
For earlier bounds on simultaneous representations and the role of
the practical component see \citet{Kim}.

I distinguish the requirement of representing \emph{every} integer
from that of representing \emph{some} integer. Set
\[
 D_\lambda(t)=\dens\{n:\Sp(n)\cap[\lambda t,t]\ne\varnothing\},
 \qquad R_t(n)=t-\max(\Sp(n)\cap[0,t]).
\]
Thus $D_1(t)=d_t$. The following result concerns the full range of
exponents in an interval ending at one, not merely a single choice
of two exponents.

\begin{theorem}\label{gap}
There exists an absolute $\alpha_0<1$ such that for every fixed
$\alpha_0<\alpha<\beta<1$ and every fixed integer $F\ge1$,
\[
 \dens\{n:\mu^2(n)=1,\ (n,F)=1,\ R_t(n)\le t^\beta,\
                \dist(t,\Sp(n))>t^\alpha\}
 \asymp_{\alpha,\beta,F} A(t)^{-1}.
\]
\end{theorem}
\begin{corollary}\label{loss}
There are absolute constants $\kappa,c>0$ such that, uniformly for
$1/2\le\lambda\le 1-t^{-\kappa}$ and all sufficiently large $t$,
\[
 D_\lambda(t)-d_t\asymp A(t)^{-1},\qquad d_t\le(1-c)D_\lambda(t).
\]
\end{corollary}
The lower bound follows by fixing one pair in \cref{gap}
and taking $\kappa=1-\beta$. The upper bound and the ratio statement
follow from $D_{1/2}(t)\ll A(t)^{-1}$ in \cref{sec:upper}.

The following estimate makes the dependence on the multiplicity
explicit. Let $Z_a(n,t)=\#(\Div(n)\cap(at,t])$ and
$\omega=-\log\log 2/\log 2=0.52876\ldots$.
\begin{theorem}\label{mult}
For fixed $0<a<1$ and $B_0>0$, uniformly for
$1\le v\le\exp(B_0\sqrt K)$,
\[
     \dens\{n: Z_a(n,t)\ge v\}
          \asymp_{a,B_0}\frac{1+\log v}{A(t)v^\omega}.
\]
The upper bound holds for every $v\ge1$.
\end{theorem}
For fixed relative windows the order estimate can be refined.
Let $B_{\rm M}$ be the prime Mertens constant, so that
$\sum_{p\le t}p^{-1}=K+B_{\rm M}+o(1)$.
\begin{theorem}\label{profile}
For every fixed $0<\lambda<1$ there is a continuous positive
one-periodic function $P_\lambda$ such that
\begin{equation}\label{eq:phase}
 A(t)D_\lambda(t)=P_\lambda((K+B_{\rm M})/\ell)+o(1).
\end{equation}
The same formula, with a continuous real one-periodic profile, holds
for the mean of any bounded real function of finitely many counts
$\#(\Div(n)\cap(c_jt,b_jt])$, $0<c_j<b_j\le1$, provided it vanishes
on the zero vector.
\end{theorem}
Periodicity here allows a constant function. Neither the constancy
of these profiles nor the convergence of $A(t)d_t$ is asserted.
In fact \cref{loss} implies a strict inequality at each phase:
for some absolute $c'>0$,
\begin{equation}\label{eq:strict}
 \limsup_{\substack{t\to\infty\\(K+B_{\rm M})/\ell\to\theta\bmod 1}}
 A(t)d_t\le\inf_{1/2\le\lambda<1}P_\lambda(\theta)-c'.
\end{equation}

\paragraph{Outline of the proof.}
I split the primes into blocks of reciprocal mass $\log 2$.
A Poisson change of measure separates two costs: the change in the
total number of prime factors contributes $X^{-\delta}$, and a
walk constrained to return near its minimum contributes $K^{-3/2}$.
For the upper bound one must control multiplicity as well as the
presence of a divisor. The resulting estimate also allows the walk
to be truncated at both ends in the proof of \cref{profile}.

For the lower bound I use the ideas of proper cubes, high prime
tests and lifting from \citet[Section~6]{KK}. I need a construction
at a prescribed target, with no loss in the walk probability.
The divisors of a small squarefree product supply a family of sums
separated both over the reals and modulo suitably chosen denominators.
For the modular estimate the subproduct is allowed to vary with the
denominator. Near a rational frequency I use a different estimate:
a positive proportion of logarithmic endpoints have sufficiently
many separated divisors to their left. Choosing one such endpoint
at random pays for a prime that moves those divisors close to a
reserve divisor. Fourier inversion then gives bounded coefficients
for all targets in the interval. I remove the coefficients using
a squarefree auxiliary product.

The size of the constructed product matters. It permits a second
application at the smaller target $\lfloor t/p\rfloor$, with $p$
a large prime. This gives the shortfall in \cref{gap}
without a second approximation argument. \Cref{sec:power}
also treats intervals $[t^\alpha,t]$.

Finally I condition the same prime counts on their endpoint and
a lower barrier. For the resulting paths I prove a joint local
limit for the logarithms of the divisors. Ranks of binary matrices
control coincidences, as in the local random energy model for
partitioning \citep{REM}, but divisors sharing all their large
prime factors must be treated as one family. The proof of
\cref{main} does not use this limiting argument.

\section{An upper bound and a truncation estimate}\label{sec:upper}
\subsection{The dyadic upper bound}
I first prove the upper estimate of \cref{mult} in a slightly
more flexible form. Uniformly for $\sqrt t\le y\le t$
and real $v\ge1$,
\[
 \dens\{n:\#(\Div(n)\cap(y/2,y])\ge v\}
 \ll X^{-\delta}K^{-3/2}(1+\log v)v^{-\omega}.
\]

Put $u=\ell^{-1}\sum_{p\le t}1/p$, and take
$k=\lceil u\rceil$ or $\lceil u\rceil+1$. Write $\rho_t=k-u$.
Assign consecutive intervals of lengths $1/(\ell p)$ on $[0,u]$ to
the primes $p\le t$ in decreasing order. Give the remaining interval
$[u,k]$ label $1$. Number the unit blocks by $j=1,\ldots,k$ from
the small-prime end, so block $j$ is $[k-j,k-j+1)$. A draw in a
block reads the label at a uniform point. By Mertens' theorem,
$2^k\asymp X$ and, for prime labels in block $j$, $\log p\asymp2^j$.
The probability that the log label lies in any given unit interval
is $O(2^{-j})$, by the prime number theorem and partial summation.
Unit labels occur only in the first two blocks and satisfy the
same probability bound. All estimates are uniform in the padding.

For the finitely many primes in these blocks the density model gives
independent geometric valuations by the Chinese remainder theorem.
One can generate a valuation with independent Poisson variables of
means $1/(a p^a)$, each occurrence adding $a$ to the valuation, since
\[
 \exp\left(\sum_{a\ge1}\frac{z^a-1}{a p^a}\right)
 =\frac{1-1/p}{1-z/p}.
\]
Only primes $\le t$ are needed. For $a=1$
use independent Poisson counts $n_j$ of mean $\log 2$ and $n_j$
independent draws in block $j$. For $a\ge2$ keep the prime powers
at primes $\le t$ separately and let $R$ be their product,
$T=\log R$, $D_R=\#\Div(R)$. They are independent of the block draws.
Let $n_t$ be $R$ times the product of all single draws,
including any unit labels. Indeed Poisson splitting gives mean
$1/p$ for the single occurrences of $p$, independently even for
primes straddling a boundary. For each fixed integer $s>0$,
\begin{equation}\label{jumps}
                    \E[D_R^s(1+T)^s]\ll_s 1 .
\end{equation}
Indeed $D_R\le\prod(a+1)$ over the occurrences, and $1+T$ is bounded
by the product of $1+a\log p$ over them. Apply the Poisson formula
and sum $((a+1)(1+a\log p))^s/(ap^a)$ over $p,a\ge2$.
Every divisor relevant to a representation is a divisor of $R$
times a subset product of the single draws. This may count a divisor
more than once, which is harmless for an upper bound.

Put $N_j=\sum_{l\le j}n_l$, $N=N_k$, $S_j=j-N_j$, $S_0=N_0=0$.
Let $-m=\min_{0\le j\le k}S_j$, attained first at $i$, and put $h=S_k$.
Define
\[
 G_j=1+T+\sum_{l\le j}2^{l-j}n_l,\qquad
 W=1+2^{-k}(1+T)^2+\sum_{j=1}^k 2^{j-k}n_jG_j^2 .
\]
For $\sqrt t\le y\le t$ let $Z_y$ count divisors in $(y/2,y]$
of the generated product. Conditional on $R$ and the counts, I claim
\begin{align}
 \E[Z_y\mid R,(n_j)]&\ll D_R 2^{N-k} W,\label{many}\\
 \Prob(Z_y>0\mid R,(n_j))&\ll 2^{N-k-m}G_i W.\label{one}
\end{align}
If the last selected single draw is in block $j$, the size of the
divisor requires $2^j G_j\gg 2^k$. For \eqref{many}, sum over
at most $2^N$ subsets, $D_R$ choices from $R$, and a distinguished
selected draw in the last block (at most $n_j$ choices). Exposing all but that draw costs
$O(2^{-j})$ in probability. Use
\[
 2^{k-j}{\bf1}_{2^jG_j\gg2^k}\ll 2^{j-k}G_j^2.
\]
If no single draw is selected, then $T\gg2^k$ is necessary.
In this case $W\ge 2^{-k}(1+T)^2\gg2^k$, which covers all
$D_R$ possible divisors.

For \eqref{one}, forget all choices up to $i$ and all choices from
$R$. Their total logarithmic range is $O(2^i G_i)$. For the
$2^{N-N_i}$ remaining subsets, a last selected draw in block $j>i$
has probability $O(2^iG_i 2^{-j})$ to land in the enlarged interval.
Use the same inequality and $N_i=i+m$. If there is no such draw,
$2^i G_i\gg 2^k$ is necessary, in which case the right side of
\eqref{one} is bounded below by a positive constant.
This proves both estimates.

Change the Poisson means of the counts to one, writing $\E_1$
for the new expectation. With $b=1/\log 2$ the likelihood ratio is
\[
 e^{k(1-\log 2)}(\log 2)^N=2^{-k\delta}b^h .
\]
For $v\ge1$ take the minimum of \eqref{one} and
\eqref{many} divided by $v$, and use $D_R,G_i\ge1$ to get
\begin{equation}\label{tail}
 \Prob(Z_y\ge v)\ll
 X^{-\delta}
 \E_1\!\left[(b/2)^{h+m} b^{-m}\min(1,2^m/v)D_R G_i W\right].
\end{equation}

Here is the walk estimate needed to finish. For either sign of
the centered Poisson increments, let $p_l^+(a,c)$ denote the
probability of going from $a\ge0$ to $c\ge0$ in $l$ steps while
staying nonnegative. Then
\begin{equation}\label{killed}
 p_l^+(a,c)\ll(a+1)(c+1)(l+1)^{-3/2}.
\end{equation}
For either sign the probability of survival to time $l$ starting
from $a$ is $\ll(a+1)/\sqrt{l+1}$. Indeed stop on exit from $[0,B)$,
$B=\lceil\sqrt l\rceil$, assuming $l\ge1$ and $a<B$.
The overshoot has bounded first and second moments on either exit
side by the factorial decay of Poisson tails. Optional stopping for
the position and its square minus elapsed time gives upper exit
probability $O((a+1)/B)$ and mean exit time $O((a+1)B)$.
For fixed $B$ the exit time has a geometric tail by runs of identical
steps. Markov's inequality proves the survival bound. For \eqref{killed}
split into thirds, reverse the last third and use the unrestricted
maximum atom $O((l+1)^{-1/2})$ in the middle by Stirling's formula.

For fixed $i,m,h$ the expectation of $D_R G_i W$ on the event
specifying that triple under the new law is
\begin{equation}\label{moment}
 \ll \frac{(m+1)(h+m+1)}{(i+1)^{3/2}(k-i+1)^{3/2}} .
\end{equation}
Indeed, by \eqref{jumps} it suffices to insert any monomial of degree
at most four in the counts, since the nonnegative coefficients from
the geometric sums have bounded total. Expand into falling factorials.
For independent Poisson variables of mean one the expectation with
such factors equals the probability of the event evaluated after
adding the prescribed counts, at most four in total, to the variables.
Thus the unmodified path stays at or above $-m$, has height in
$[-m,-m+4]$ at $i$, and ends in $[h,h+4]$. Split at $i$ and
apply \eqref{killed} twice after shifting by $m$. This gives
\eqref{moment}, also at the endpoints. Sum over $i$ to get the
factor $O(k^{-3/2})$. The weights in \eqref{tail} now separate.
The sum over $h+m\ge0$ converges since $b<2$, and splitting at
$m=\lfloor\log_2 v\rfloor$ gives
\[
  \sum_{m\ge0}(1+m)b^{-m}\min(1,2^m/v)
           \ll (1+\log v)v^{-\omega},
\]
since $1<b<2$. This gives the asserted dyadic bound. The split
at $\log_2 v$ is significant: replacing the minimum by a fixed
geometric mean would lose either the exponent or the logarithm.

The expected sum of divisors of $n$ below $\sqrt t$ is at most
$\sqrt t$, so the probability that they contribute at least $t/4$ is
$O(t^{-1/2})$. Otherwise any representation in $[t/2,t]$ needs at least
$c\,2^l/(l+1)^2$ divisors in some $(t2^{-l-1},t2^{-l}]$ with
$t2^{-l}\ge\sqrt t$, for a small absolute $c>0$, by summing
the contributions. Apply the last estimate with
$v=\max(1,c\,2^l/(l+1)^2)$ and sum over $l\ge0$ to obtain $D_{1/2}(t)\ll A(t)^{-1}$.

More precisely let $g$ be the conditional mean, given the block
counts, of any test bounded in absolute value by the indicator of
a hit in $[\lambda t,t]$, with $0<\lambda\le1$ fixed. The same
argument with thresholds multiplied by $\lambda$ gives
\begin{equation}\label{eq:truncate}
 \lim_{H\to\infty}\limsup_{t\to\infty}
     A(t)\E\big[|g|\ind_{\{m+|h|>H\}}\big]=0.
\end{equation}
Indeed, for divisors below $\sqrt t$ use the exceptional probability
$O_\lambda(t^{-1/2})$ without restricting the walk. For the other
divisors retain the indicator in \eqref{tail}; the bound
\eqref{moment} gives a tail of a convergent series, uniformly after
summation over the dyadic intervals. In particular with $\lambda=1$
the upper bound holds for $d_t$.

\subsection{A matching lower bound for large multiplicities}\label{sec:mult}
I prove the reverse inequality in \cref{mult}. In this
subsection number the blocks from the large-prime end:
$C_i=n_{k-i}$, $0\le i<k$, $L_i=\sum_{j<i}C_j$ and $Y_i=L_i-i$.
Under $\Prob_1$ these are the partial sums of independent steps
$\operatorname{Pois}(1)-1$. For fixed $D>0$ and integers
$0\le m\le D\sqrt k$, let
\[
             \mathcal E_m=\{\min_{0\le i\le k}Y_i\ge0,\ Y_k=m\}.
\]
I will use
\begin{equation}\label{eq:ballot}
             \Prob_1(\mathcal E_m)\asymp_D (m+1)k^{-3/2}.
\end{equation}
The upper bound follows from \eqref{killed}. For the lower bound, a cyclic
shift at a minimum gives a nonnegative path for any sequence of
total $m\ge0$. This suffices for $m=0$. For $m\ge1$ put
$X_i=Y_i-Y_{i-1}$ and call a shift good if its partial sums are
nonnegative. On every sequence of total $m$,
\[
      m\le\sum_{\text{good shifts starting at }i}(X_i)_+ .
\]
Indeed first rotate at a minimum. For each level $a=0,\ldots,m-1$
take the last time the rotated path is at or below $a$. The next
step starts a good shift, including after wraparound, and a positive
step of size $j$ can account for at most $j$ levels. Rotations here
are counted by their starting indices. By exchangeability and Stirling,
\[
 \E_1[(X_1)_+\ind_{\mathcal E_m}]
           \ge(m/k)\Prob_1(Y_k=m)\gg_D m k^{-3/2}.
\]
The part with $X_1>H$ is at most
$C(m+1)k^{-3/2}\E_1[(1+X_1)^2\ind_{\{X_1>H\}}]$
by \eqref{killed} after the first step. Take $H$ large in terms of
$D$ and divide by $H$ to obtain \eqref{eq:ballot}.

Conditional on $\mathcal E_m$, a positive proportion of the arrays
satisfy, with fixed $A_D$,
\begin{equation}\label{eq:regular}
 C_0=C_1=1,\quad C_i\le A_D(1+\min(i,k-i))^2,\qquad
                   \sum_{i=0}^k 2^{-Y_i}\le A_D .
\end{equation}
Indeed specifying the first two counts to be one costs only a
constant by \eqref{eq:ballot} with $k-2$ steps. The conditional mean
of each $C_i$ is $O_D(1)$: before adding one count in the Poisson
formula the walk stays above $-1$ and ends at $m-1$, so apply
\eqref{killed} from 1 to $m$. Splitting at time $i$ and using
\eqref{killed} twice gives
\[
 \Prob_1(Y_i=j\mid\mathcal E_m)
   \ll_D (1+j)^2(1+\min(i,k-i))^{-3/2}\quad(j\ge0).
\]
Thus the sum in \eqref{eq:regular} has bounded conditional mean.
Markov's inequality and a union bound give the assertion.

Fix such counts and $0<a<1$. A label in block $i$ has log at most
$C X2^{-i}$. Take a fixed $J\ge2$ large enough that the sum of all
logs in blocks $i\ge J$ is at most $0.02X$, by \eqref{eq:regular}.
Use both initial slots, no slots in $2\le i<J$, and any subset of
the remaining $M=N-L_J$ slots. Write $U$ for the number of these
labelled products in $(at,t]$. Then
\begin{equation}\label{eq:twohits}
           \E U\gg_{a,D} 2^m,\qquad
           \E U^2\ll_{a,D} 2^{2m},
\end{equation}
where only the labels are random. In fact $2^M\asymp_D X2^m$.
Require the log in block 1 to be between $0.30X$ and $0.32X$;
this costs a constant. For every choice in the tail the required
log in block 0 then lies in a fixed-length interval inside
$[0.65X,0.71X]$, with probability $\gg_a1/X$. This uses the
prime number theorem on a fixed multiplicative interval, since
the normalized log ranges of blocks 0 and 1 tend respectively to
$[1/2,1]$ and $[1/4,1/2]$. This proves the first bound.

For two independent uniform subsets of the tail, equality has
probability $2^{-M}$ and one hit costs $O_a(1/X)$. Otherwise the
probability that their first difference is in block $i$ is at most
$2^{L_J-L_i}$. Expose all draws except a differing slot there
and the slot in block 0. For two hits the difference of the log
products lies in $[-|\log a|,|\log a|]$, costing $O_a(2^i/X)$
at the differing slot. The common initial slot then costs $O_a(1/X)$.
Hence
\[
 \E U^2\ll_a 2^{2M}\left(\frac{2^{-M}}X+
            \frac{2^{L_J}}{X^2}\sum_{i\ge J}2^{-Y_i}\right)
                 \ll_{a,D} 2^{2m}.
\]
This proves \eqref{eq:twohits}. By the second moment inequality
$U\gg_{a,D}2^m$ with probability bounded below.

To pass to distinct divisors, reserve the last $B$ blocks, for
a large fixed $B$. Outside them the probability of repeated labels
or unit labels tends uniformly to zero as $B\to\infty$. At distance
$j$ blocks from the small-prime end the maximum atom is
$O(\exp(-c2^j))$ for large $j$, the number of slots is
$O_D((1+j)^2)$, and each prime meets at most two adjoining blocks.
On the complementary event any given product has at most
$2^{O_D((1+B)^3)}$ descriptions, by first fixing all choices in
the reserved blocks. Choose $B$ after the second moment estimate.
It follows that the distinct count is at least $c_{a,D}2^m$
with probability bounded below. Higher prime powers can only
add divisors.

For $1\le v\le\exp(B_0\sqrt K)$, take $D$ sufficiently large in
terms of $B_0$, then take the smallest $m\ge0$ with
$c_{a,D}2^m\ge v$, decreasing $c_{a,D}$ to at most $1/2$.
For all large $t$ this lies in the range of \eqref{eq:ballot}.
On $\mathcal E_m$ the total count is $k+m$. Returning to the original
measure gives density at least a constant times
\[
       2^{-k\delta} b^{-m}(1+m)k^{-3/2}
          \asymp_{a,B_0} A(t)^{-1}(1+\log v)v^{-\omega},
\]
where $b=1/\log 2$ and $\omega=\log_2 b$. This proves
\cref{mult}; for the upper bound cover $(at,t]$ by a fixed
number of dyadic windows and use the union bound.

\section{Prime configurations for exact representation}
From now until the end of \cref{sec:power}, $k$ denotes
the number of core windows, not the number of blocks used for the
upper bound. I first construct a squarefree product with all prime
factors large, allowing bounded coefficients. Small primes enter
only in \cref{sec:lift}.
Choose a sufficiently small fixed $\epsilon>0$ as
specified below. Take $V_0$ sufficiently large in terms of $\lambda$ and $F$. Put
\[
 k=\left\lfloor\log_2\frac{\epsilon X}{V_0}\right\rfloor,\quad
 V=\epsilon X2^{-k},\quad D=V2^k=\epsilon X .
\]
Thus $k\asymp K$ and $V_0\le V<2V_0$. In the lower bound, a
quantity denoted by $o_*(1)$ can be made arbitrarily small by first
choosing $V_0$ sufficiently large and then taking $t$ sufficiently
large. All constants in the prime separation and test estimates
are independent of $V_0$ unless indicated otherwise.
A prime draw in a log interval $I$ chooses $p$ with $\log p\in I$
with probability proportional to $1/p$. I use independent draws.
The $k$ core windows, indexed by $1\le j\le k$, are
$[V2^{j-1},V2^j)$. In window $j$ take $n_j$ primes.
Write $S_j=j-\sum_{l\le j}n_l$, $S_0=0$.

\begin{lemma}\label{walk}
If the $n_j$ are independent Poisson variables of mean one, the event
\[
 S_k=0,\qquad 0\le S_j\le C_0(1+\min(j,k-j))^{2/3},\qquad
 2^{-S_j}\le C_0(1+\min(j,k-j))^{-10}
\]
has probability $\gg k^{-3/2}$ for some fixed $C_0$.
\end{lemma}
\begin{proof}
The return probability is $\asymp k^{-1/2}$ by Stirling's formula.
At least one cyclic shift of any bridge stays nonnegative, giving the
lower bound before imposing the two further restrictions.

Apply \eqref{killed} to the two parts at time $j$.
Consequently conditional on the nonnegative bridge,
\[
 \Prob(S_j=h\mid\text{bridge staying nonnegative})
 \ll (h+1)^2(1+\min(j,k-j))^{-3/2}.
\]
The conditional probability that some height is below
$10\log_2(1+l)-\log_2 C_0$, where $l=\min(j,k-j)$, tends to zero
as $C_0$ grows, by summability of
$(1+\log(1+l))^3(1+l)^{-3/2}$ and dominated convergence.
For the upper height restriction retain the killed transition bound only
on the longer side. With $l=\min(j,k-j)$ the conditional upper tail
above $H$ is bounded by
$O(\E[(1+|T_l|){\bf1}_{|T_l|>H}])$, where $T_l$ is a centered
Poisson variable of parameter $l$. The exponential moment bound
$\Prob(|T_l|>x)\le 2\exp(-c\min(x^2/l,x))$ for $l>0$
makes these tails summable over $l$ at $H=C_0(1+l)^{2/3}$,
with sum tending to zero as $C_0$ grows. This proves the lemma.
\end{proof}

Fix any configuration in \cref{walk}. Index primes by window
order, arbitrarily within windows. Write $j(i)$ for the window of $p_i$,
$U_i=V2^{j(i)-1}$, $M_i=p_1\cdots p_i$, $M_0=1$, $M=M_k$.
The bounds just proved imply
\begin{align}
 &j(i)\ge i,\qquad
 j(i)\le i+C_1(1+\min(i,k-i))^{2/3},\label{index}\\
 &\sum_{i\le k}2^{i-j(i)}\ll 1,\qquad
 \log M\le C_2 D\le 10^{-4}X .\label{sum}
\end{align}
Indeed $j(i)-i\le S_{j(i)-1}$, which gives \eqref{index} by absorbing
the sublinear term for the left endpoint. Sum geometrically within
each window for the first bound of \eqref{sum}; for the second use
$n_j\le1+S_{j-1}$ and sum from the right. Fix $\epsilon$ small enough
for \eqref{sum}.

Put $r_i=1+\min(i,k-i)$, $f_i=10 r_i^2$. For the draw at index $i$
subdivide its window into equal log intervals of width between
$1/(2f_i)$ and $1/f_i$. Write $v_i$ for the sampled left endpoint.
Conditional on these labels the draws remain independent.
By the prime number theorem with classical error term the reciprocal
mass of such an interval is $\asymp 1/(f_i v_i)$, since $f_i\ll (i+1)^2$
and $v_i\ge V2^{i-1}$. A whole window $j$ has mass
$\log 2+O(\exp(-c\sqrt{V2^{j-1}}))$. The maximum conditional atom
is $O(f_i v_i e^{-v_i})$. I will also use
\begin{equation}\label{short}
 \Prob(p_i/e^{v_i}\in I\mid v_i)\ll f_i |I|,
 \quad e^{-v_i/2}\le |I|\le1 .
\end{equation}
For primes in a reduced class modulo $q$ in any interval of
length $L>q$, I use the Brun--Titchmarsh bound
$\ll L/(\varphi(q)\log(L/q))$ of \citet{MV}. This gives
\eqref{short} with $q=1$ for intervals
of length at least $e^{v_i/2}$, by dividing reciprocal masses.
For shorter $I$ one may enlarge it to length $e^{-v_i/2}$.

I record a tail version of \eqref{sum}:
\begin{equation}\label{middle}
          \sum_{r_i>R}2^{i-j(i)}\ll R^{-9}\qquad(R\ge1).
\end{equation}
Indeed, for $r_i>R$ and $R$ large, \eqref{index} implies
$\min(j(i),k-j(i))\ge R/3$. Within window $j$ the sum is at most
$2\cdot 2^{-S_j}$. Apply the lower height restriction in
\cref{walk} and sum over windows.

\section{Real separation and right endpoints}
A subset $E$ of indices has position $w(E)=\sum_{i\in E}v_i$ and
divisor $d(E)=\prod_{i\in E}p_i$, so that, by $\sum_i 1/f_i<1$,
$0\le \log d(E)-w(E)\le1$. In each occupied bin
$[lV,(l+1)V)$ choose one such subset by a deterministic rule
depending only on the labels.
\begin{lemma}\label{bins}
With probability at least $3/4$ there are $\gg X/V$ occupied bins.
On this event there are $\gg X/V$ occupied bins with right endpoints
$z=(l+1)V$ such that $c_0X\le z\le 0.001X$ and
\[
 \#\{\text{occupied bins in }[z-hV,z)\}\ge \rho h
 \quad(1\le h\le z/V,\ h\text{ integral})
\]
for fixed $c_0,\rho>0$.
\end{lemma}
\begin{proof}
Two independent uniform subsets agree with probability $2^{-k}$.
If $i$ is the last differing index, equality of bins restricts $v_i$
to an interval of length $2V$, of probability $O(V/U_i)$ by prime
sampling in its whole window. Thus the expected collision probability
conditional on the labels, averaged over the labels, is at most
$2^{-k}+\sum_i 2^{i-k-1}O(V/U_i)\ll 2^{-k}$ by \eqref{sum}.
Markov's inequality and Cauchy--Schwarz give the first assertion.
Take the running count of occupied bins up to bin number $m$ minus
$\rho m$, starting at zero. For small fixed $\rho$ its final value
is $\gg X/V$ by \eqref{sum}. Each strict new maximum increases the
record by at most one, and has the claimed backward counts.
Discarding the first $c_0X/V$ bins costs little for small $c_0$.
\end{proof}

Set $\eta=10^{-6}$ and $H=\lfloor e^{\eta V}\rfloor$.
Repetitions of primes have probability $o_*(1)$ by the atom bound,
summing first over the later index and using $v_i\ge V2^{i-1}$.
\begin{lemma}\label{real}
With probability $1-o_*(1)$ both assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every nonzero coefficient vector $|a_d|\le 2H$ of integers on the
divisors of any prefix $M_i$ satisfies
\[
 \left|\sum_{d\mid M_i}a_d d\right|
 \ge \exp(-20\eta V2^i)\max_{a_d\ne0}d .
\]
\item For all but $o_*(1)X/V$ bin endpoints $z$ in \cref{bins}, simultaneously for every integer
$V\le u\le 2X$, take the chosen divisors of bins lying entirely in
$[z-u/100,z)$. For any nonzero integer vector $|a_d|\le 2H$
on these divisors,
\[
                 \left|\sum a_d d\right|\ge e^{z-u/8}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For the first part work with monomials indexed by subsets,
so the variables are still independent before excluding repeats.
Condition on all the labels and use induction,
starting at $1$. Write a sum as
$A+p_i B$ and let $a,b$ be the respective largest active monomials
in $A,B$ (zero for empty support). Put $T=\max(a,e^{v_i}b)$.
If $B=0$ the assertion follows immediately. Otherwise the induction
bound gives $|B|\ge b e^{-20\eta V2^{i-1}}$.
If $|A+p_i B|<2T e^{-20\eta V2^i}$ is possible, then
$T=e^{v_i}b$ gives the next inequality directly, while $T=a$ gives
it by the lower bound for $A$ and the triangle inequality. In either case
$e^{v_i}|B|\ge T e^{-20\eta V2^{i-1}}/4$.
Hence the bad values of $p_i/e^{v_i}$ lie in an interval of length
$\ll e^{-10\eta V2^i}$. This length bound can be used in
\eqref{short} since $v_i\ge V2^{i-1}$. There are at most
$(4H+1)^{2^i}\le e^{2\eta V2^i}$ vectors. Summing proves the claim,
since $\max(a,p_i b)\le 2T$.

For the second assertion I first impose a restriction on the
labels at an endpoint. For each integer $u\ge V$ discard an endpoint
$z$ if two different subsets with positions in $[z-u/100,z)$ have
last differing index $l$ with $r_l>u$. The expected number of
ordered pairs with positions within $u$ of each other and such a last
difference is at most
\[
  2^{2k}\sum_{r_l>u}2^{l-k-1}O(u/U_l)
             \ll 2^k(u/V)u^{-9}.
\]
Indeed expose all draws except the differing draw at $l$, use the
whole-window prime law as in \cref{bins}, and apply
\eqref{middle}. Each pair affects at most $1+u/V$ endpoints.
Summing over $u\ge V$ and using $2^k\asymp X/V$ gives expected loss
$o_*(1)X/V$. By Markov's inequality, with probability $1-o_*(1)$
the loss is $o_*(1)X/V$ (take the square root of the relative
expectation as the threshold).

Now fix the labels, a surviving endpoint $z$, $u$ and a vector. Take as
small variables the prefix through the last window with lower endpoint
less than $u$, or the empty prefix if there is none. Write $i$ for
its length. Then $V2^i\le 2u$. Condition on the small variables with
the first assertion valid for this prefix. Group the terms by their
monomials in the remaining variables. On writing $x_j=p_j/e^{v_j}$
for those variables and dividing the sum by $e^z$, each occupied
monomial has a coefficient of absolute value at least
\[
 e^{-u/100-20\eta V2^i}\ge e^{-0.011u}
\]
by the prefix estimate. Indeed for a fixed subset $J$ of the large
variables the coefficient is
\[
 e^{-z+\sum_{j\in J}v_j}\sum_{d\mid M_i}a_{d,J}d .
\]
Each active term before cancellation has size at least $e^{-u/100}$
after removing its integer coefficient, by the location of its bin.
The number of monomials is at most $1+u/V$.

Here is a small concentration argument for this multilinear polynomial
$P$. Isolate one monomial by successively choosing a coordinate on
which the remaining monomials differ and keeping the smaller nonempty
class, according as the coordinate is absent or present. This takes at
most $\lceil\log_2(1+u/V)\rceil$ steps. Each separating coordinate $j$ can be chosen with $r_j\le u$:
two different remaining monomials differ outside the small prefix,
and their last difference must obey this bound by the endpoint
restriction. Previously chosen coordinates are common to the retained
class. Thus $f_j\le10u^2$. At each step pass from
$A+x_j B$ to $A$ or $B$ as prescribed. With $\lambda=e^{-u/8}$,
uniformly for fixed real $A,B$,
\[
 \E (|A+x_j B|+\lambda)^{-1/2}
 \ll u^2(\max(|A|,|B|)+\lambda)^{-1/2}
       +e^{-u/3}.
\]
Indeed if $|A|>4|B|$ this is immediate. Otherwise, when $|B|>\lambda$,
the probability of $|A+x_jB|\le s|B|$ for $0<s\le1$ is
$\ll u^2(s+e^{-u/2})$ by \eqref{short}. Sum dyadically down to
$s=e^{-u/2}$, bounding the last contribution by
$O(u^2e^{-u/2}\lambda^{-1/2})$. The case $|B|\le\lambda$ with
$|A|\le4|B|$ is trivial.
Integrating the chosen coordinates in order, bounding the maximum
below by the retained coefficient at each step, gives
\[
 \Prob(|P|<\lambda)
 \ll e^{-u/16}(Cu^2)^{2+\log_2(1+u/V)} e^{0.006u}
 \le e^{-0.05u}
\]
for large $V_0$, since $(\log u)^2=o(u)$. Only the small prefix
has been exposed under the separation condition. No later variable
has been conditioned on the success of the other prefixes.
There are at most $\exp(2\eta V(1+u/V))$ vectors per window and
$O(X/V)$ endpoints. Summing over $u$, the probability for a fixed endpoint
of failure together with prefix success is $O(e^{-0.04V})$.
By Markov's inequality at most $e^{-0.01V}X/V$ endpoints fail
with probability $1-o_*(1)$ on prefix success. This is why a positive
proportion of usable endpoints suffices.
\end{proof}

\section{Separation modulo small denominators}
It is important that
the subproduct chosen in this lemma is allowed to depend on $q$.
\begin{lemma}\label{mod}
Given any fixed $\xi>0$, for a sufficiently small fixed $\tau>0$, with probability $1-o_*(1)$,
simultaneously for all integers $e^V\le q<e^{\tau X}$ there is a
subproduct $N\mid M$ such that
\[
 \log N\le \xi X,\qquad V\,\#\Div(N)\gg\log q,\qquad
 \sum_{d\mid N}a_d d\not\equiv0\pmod q
 \quad(0\ne(a_d),\ a_d\in\mathbb Z,\ |a_d|\le2H).
\]
\end{lemma}
\begin{proof}
Put $W=\log q$ and $J=\lfloor\log_2(W/V)\rfloor$.
Choose a large absolute integer $m_0$, then take $\tau$ small enough
that $k-J\ge 2m_0$ throughout. For $J<m_0$ use $N=1$, since $2H<q$ and
$V>2^{-m_0}W$.
Otherwise put $m=\min(J,k-J)$ and
$i=J-\lceil C_3 m^{2/3}\rceil$, with $C_3$ sufficiently large in terms
of \eqref{index} and $m_0$ large enough that $i\ge J/2$.
Then $\log M_i\le W/20$. To see this, for $l\le i$,
$\min(l,k-l)\le m+J-l$, so
$j(l)\le J-(J-l)/2$ by \eqref{index} and the choice of $C_3$.
Sum the resulting geometric bound.
Start with $M_i$ and assume its signed sums in \cref{real}\,\textup{(i)}
are nonzero for nontrivial vectors. Their absolute values are at most
$2H2^iM_i\le e^{W/10}$.

Use as trials the indices from $J+4$ to $J+\lfloor m/2\rfloor$.
Their primes have log at least $4W$ and $\log v_l=O(J+\log V)$
by \eqref{index}. Conditional on the labels, for any divisor $d$ of
$q$ the probability of one residue modulo $d$ is at most
$Cf_l v_l/d$ by counting integers and the reciprocal mass bound.
When the current product contains $a$ primes let $G$ be the maximum
of $\log\gcd(q,S)$ over its nontrivial signed sums with coefficients
bounded by $2H$. Accept a trial prime if the new maximum is at most
$G+R_a$, where
\[
 R_a= 10\eta V2^{a+1}+C_4 W/m .
\]
Stop on reaching $J$ primes. A rejection requires a sum $A+p_l B$
with $B$ a nontrivial old sum and a divisor $d\mid q$ with
$\log d>G+R_a$ dividing that sum. Since $\gcd(B,d)\le e^G$,
the congruence restricts $p_l$ to one class modulo
$d/\gcd(B,d)>e^{R_a}$, if soluble. Consequently the conditional
rejection probability is at most
\[
 (4H+1)^{2^{a+1}}\tau_0(q) Cf_l v_l e^{-R_a},
\]
where $\tau_0$ is the divisor function. Here $C_4$ is a sufficiently large absolute constant. Indeed
$\log\tau_0(q)\ll W/\log W\ll W/m$ (split prime factors at $\sqrt W$,
bounding the small part by $(1+W/\log 2)^{\sqrt W}$ and the large
part by $2^{2W/\log W}$), and $\log(Cf_l v_l)\ll W/m$ uniformly.
Fix $C_4$ large enough to give a rejection bound $e^{-25W/m}$.

The total permitted increase of $G$ over accepted steps is at most
$20\eta W+C_4 W\lceil C_3m^{2/3}\rceil/m<W/2$ by increasing $m_0$.
There are at least $m/3$ trials and at most $m/12$ needed successes.
Failure requires at least $m/4$ rejections. For any prescribed
indices of these rejections, successive conditioning multiplies
their probability bounds; a union bound over subsets gives at most
$2^m e^{-25W/4}\le q^{-5}$.
This bound applies after exposing only the starting prefix and labels;
no assumption on future primes was used. Repeated primes may be treated
as formal separate variables in the trial, with repeats excluded
globally at the end. Sum over $q\ge e^V$ and use \cref{real}\,\textup{(i)}
for all starting prefixes. The final $G<W$ gives the assertion,
since $V2^J>W/2$ in the nontrivial case.
All selected indices are at most $k-(k-J)/2$. For $k-J$ large,
\eqref{index} gives $j(l)\le k-(k-l)/2$ for such indices.
Summing gives $\log N\ll D2^{-(k-J)/4}\le\xi X$ on decreasing $\tau$.
\end{proof}

\section{Packing bounds}
Write $\norm{x}$ for distance to the nearest integer. For a finite
set $B$ of positive integers put
\[
 E_B(x)=\sum_{d\in B}\norm{dx}^2.
\]
I use the nonnegative trigonometric polynomial
\[
 \Psi_B(x)=\prod_{d\in B}\left(
   \frac1{H+1}\sum_{h=H}^{2H}
       \left|\frac{1}{h}\sum_{j=0}^{h-1}e^{2\pi i jdx}\right|^2
                         \right).
\]
Each factor has nonnegative Fourier weights summing to one, supported
on coefficients $|j|<2H$ with maximum at most $1/H$.
Moreover
\begin{equation}\label{psi}
 \Psi_B(x)\ge\exp(-C H^2 E_B(x)),\qquad
 |\Psi'_B(x)|\le 4\pi H\sum_{d\in B}d .
\end{equation}
For $v=\norm{dx}\le 1/(10H)$ the first estimate per factor follows
by the cosine inequality $1-\cos s\le s^2/2$ and a positive lower bound.
For $v\ge1/H$, averaging $\sin^2(\pi hv)$ gives at least $1/4$ by
the geometric sum, so the factor is $\gg(Hv)^{-2}$.
For $1/10\le Hv\le1$ use uniform Riemann sum convergence to
$\int_1^2(\sin(\pi sy)/(\pi sy))^2ds$ at $y=Hv$, strictly positive
on that compact interval. The derivative estimate follows by the
Fourier support.

If no nontrivial signed sum with coefficients bounded by $2H$
vanishes modulo $q$, the average of $\Psi_B$ on any shifted grid
of denominator $q$ is at most $H^{-|B|}$. The same bound holds
for its integral over a period under ordinary nonvanishing.
If every nontrivial signed sum has absolute value at least $T$,
the mean on any real interval of length $L$ is at most
\begin{equation}\label{integral}
                     H^{-|B|}+1/(LT).
\end{equation}
All these assertions follow by integrating the Fourier expansion,
whose weights sum to one.

\section{Tests away from zero and at rational points}\label{sec:high}
Choose $0<\xi<\eta\epsilon/1000$ and take $0<\tau<\min(\xi,0.001)$ as in
\cref{mod} with parameter $\xi/2$. Fix a distinct core satisfying all the preceding
conclusions, an event of probability at least $1/2$. Let
$t^{0.9}<r\le t$ be any integer fixed independently of the following
tests. For each $\theta=a/r$, $1\le a<r$, choose a reduced Dirichlet
approximation
\[
 \theta=h/q+\Delta,\qquad 1\le q\le Q_0=\lfloor e^{0.05X}\rfloor,
 \qquad |\Delta|\le 1/(qQ_0).
\]
Call an approximation close if $q<e^{\tau X}$ and
$|\Delta|\le e^{-(0.08+2\xi)X}$.

\begin{lemma}\label{high}
With probability $1-o_*(1)$ a fixed number of independent test primes
$P$ with log in $[0.08X,(0.08+\xi)X)$ give the following bounds
for $B$ the union of the sets $P\Div(M)$:
\begin{align*}
 E_B(\theta)&\ge X e^{-V} &&\text{for all approximations not close},\\
 E_B(\theta)&\ge e^{-V}\log q &&\text{for close approximations with }q\ge e^V .
\end{align*}
\end{lemma}
\begin{proof}
For $q\ge e^{\tau X}$ take the prefix $M_{k-b_0}$ with $b_0$ a
sufficiently large fixed constant that $\log M_{k-b_0}\le \tau X/4$,
as follows from \eqref{index}. Put $B_0=\Div(M_{k-b_0})$.
On $q$ consecutive integers $n$, $n\theta$ is within $1/Q_0$ of a
permutation of a shifted $q$-grid. By \cref{real}\,\textup{(i)} the signed
sums on $B_0$ are nonzero and of absolute value below $q$.
By \eqref{psi} the mean of $\Psi_{B_0}(n\theta)$ is bounded by
\[
 H^{-2^{k-b_0}}+4\pi H2^k M_{k-b_0}/Q_0\le e^{-cX}.
\]
In each dyadic segment $[U,2U)$ meeting the prime range, cover by
complete blocks, at most $O(U/q)$ of them. Summing reciprocal weights
over integers costs at most $O_\xi(X)$ in passing to the prime
expectation, since the total reciprocal prime mass is bounded below.
If $E_{P\Div(M)}(\theta)<X e^{-V}$ then $\Psi_{B_0}(P\theta)$
is at least $\exp(-CH^2 X e^{-V})=\exp(-o_*(1)X)$. The probability
for one test is therefore at most $e^{-c'X}$.

Suppose $q<e^{\tau X}$ but $|\Delta|>e^{-(0.08+2\xi)X}$. On one
residue class modulo $q$ in $[U,2U)$ the phases advance by step
$w=q|\Delta|\le 1/Q_0$ in absolute value. For $m\asymp U/q$ terms
the mean of $\Psi_{\Div(M)}$ is bounded, by integration over the
$m$ successive step intervals and periodicity, by
\[
 (1+1/(mw))H^{-2^k}+4\pi H2^k M w
 \ll (1+e^{2\xi X})H^{-2^k}+e^{-0.04X}\le e^{-cX}.
\]
Here $mw\asymp U|\Delta|\gg e^{-2\xi X}$ and $\log H^{2^k}\ge
\eta\epsilon X/2$. As before the probability per test is exponentially
small in $X$. A fixed number of independent tests thus suffices for
all $a$ by a union bound over at most $t$ choices.

For close approximations with $q\ge e^V$, take $N$ from
\cref{mod} and $B_1=\Div(N)$. The corresponding grid mean of
$\Psi_{B_1}$ is at most $e^{-c_1\log q}$ for a fixed $c_1>0$.
Under the prime draw each class modulo $q$ has probability
$\ll 1/\varphi(q)$ by Brun--Titchmarsh applied on dyadic segments
($q<e^{\tau X}$ and primes exceed $q$). Thus the expected value at
$Ph/q$ is $\ll (q/\varphi(q))e^{-c_1\log q}$. Here
$q/\varphi(q)\ll1+\log\log q$ by Mertens' theorem, splitting at
$\log q$. If $E_{P\Div(M)}(\theta)< e^{-V}\log q$, then
\[
 E_{B_1}(Ph/q)\le 2e^{-V}\log q+
                  2\,\#B_1\,(NP|\Delta|)^2.
\]
By the choice of parameter $\xi/2$,
it follows that $NP|\Delta|\le e^{-\xi X/2}$. The resulting necessary event
$E_{B_1}(Ph/q)\le 3e^{-V}\log q$ depends only on the reduced
fraction modulo one. By \eqref{psi} its probability is at most
$q^{-c_1/2}$ for large $t$. Taking sufficiently many independent
tests and summing over at most $q$ fractions for each $q\ge e^V$
proves the lemma.
\end{proof}

\section{Tests near the reserve}
Keep only the good endpoints of \cref{bins,real}.
For an endpoint $z$ let $B_z$ contain the chosen divisor of every
occupied bin up to and including the bin ending at $z$.
In particular $\sum_{d\in B_z}d\le 4e^z$ by the geometric series.
An endpoint test chooses $z$ uniformly from the good endpoints and
then draws a prime $P$ with
\begin{equation}\label{endwindow}
             \log P\in[\log r-z-3V,\log r-z-2V).
\end{equation}
It supplies the set $P B_z$ of divisors, all below $r$.
\begin{lemma}\label{end}
There is a fixed $L_0>200$ such that a fixed number of independent
endpoint tests, with probability $1-o_*(1)$, supply a union $B$ satisfying
\[
 E_B(\theta)\ge u e^{-V}
\]
for every close approximation with $\Delta\ne0$ and
$u=\lfloor\log(r|\Delta|)\rfloor\ge\max(L_0 V,\log q)$.
\end{lemma}
\begin{proof}
Fix $\theta$ and $z$. Among the divisors of $B_z$ use only those
of bins entirely in $[z-u/100,z)$, calling this set $B_2$.
There are $\gg u/V$ of them by \cref{bins}, using
$\min(\lfloor u/(100V)\rfloor,z/V)$ bins and $z\ge c_0 X,\ u\le X$.
All their nontrivial signed sums have absolute value at least
$e^{z-u/8}$ by \cref{real}\,\textup{(ii)}.

Partition \eqref{endwindow} into log intervals of lengths between
$1/2$ and $1$. Write one corresponding prime interval as $[U,U')$.
For any residue class $b$ modulo $q$, the integral mean over
$U\le x<U'$ of
$\Psi_{B_2}(bh/q+x\Delta)$ is, by \eqref{integral}, at most
\[
 H^{-|B_2|}+\frac{1}{(U'-U)|\Delta|e^{z-u/8}}
 \ll e^{-c u}+e^{3V-7u/8}\ll e^{-c' u}
\]
for $L_0$ large enough. To transfer this estimate to the actual
primes, partition $[U,U')$ into intervals of lengths between
$e^{0.02X}$ and $2e^{0.02X}$. On each, for fixed $b$, the
oscillation is at most
\[
 8\pi H\left(\sum_{d\in B_2}d\right)|\Delta|e^{0.02X}
 \le e^{-0.04X}
\]
by closeness and $z\le0.001X$. For a cell of length $l$ each
reduced class contributes at most $Cl/(\varphi(q)X)$ primes by
Brun--Titchmarsh, since $\log q\le\tau X$. These are the only
possible classes, including the trivial class for $q=1$. Multiply
by $1/U$, use the cell mean plus the oscillation for each class,
then sum cells and classes. The reciprocal mass of $[U,U')$ is
$\asymp 1/X$ by the prime number theorem. Thus the conditional
expectation of $\Psi_{B_2}(P\theta)$ is $\ll e^{-c'u}+e^{-0.04X}$.
By \eqref{psi} the probability of $E_{PB_z}(\theta)<u e^{-V}$
is $\le e^{-c''u}$ uniformly in $z$ for some fixed $c''>0$.

For a fixed $u$ there are $q\le e^u$, at most $q+1$ possible
numerators for each, and $O(e^u)$ choices of $a$ for each fraction
since $|a-rh/q|<e^{u+1}$. Thus $O(e^{3u})$ possibilities suffice.
Taking more than $5/c''$ tests and summing from $L_0V$ proves the claim.
\end{proof}

\section{Fourier inversion and the target}
Fix $A=20(L_0+10)$, $L=\lceil e^{AV}\rceil$ and
$Z=\lceil e^{(2A+5)V}\rceil$. Given the core, choose one good
endpoint $z$ uniformly, let $d_z$ be the divisor chosen in its last
bin, and take a fresh prime $P_0$ with
\[
 \log P_0\in[X-2AV-z-2V,X-2AV-z-V).
\]
Use the reserve $r=P_0d_z$. Then
\begin{equation}\label{reserve}
          e^{2AV}\le t/r\le e^{(2A+3)V},\qquad r>t^{0.9}.
\end{equation}
Apply \cref{high,end}, and include one further
divisor $d_*=P_*d_z$ using a fresh uniform choice of good endpoint $z$ and
a prime with
\[
 \log P_*\in[\log r-z-(L_0+5)V,\log r-z-(L_0+4)V).
\]
In particular $e^{-(L_0+6)V}\le d_*/r\le e^{-(L_0+3)V}$.
The product of all primes drawn is denoted by $n_0$. With probability
$1-o_*(1)$ over the extra draws, the two lemmas hold and the primes
are distinct: all extra draws have exponentially small maximum atom
and there are only a fixed number of them.

Write $B$ for the union of the test sets, $\{1\}$ and $\{d_*\}$.
Every member divides $n_0$ and is strictly below $r$. The bound $\sum_{d\in B}d\ll r$ follows since each endpoint test contributes at most
$4re^{-2V}$, and the high tests contribute $O(2^k e^{0.09X})$.
I claim
\begin{equation}\label{Lone}
              \sum_{a=1}^{r-1}e^{-2L E_B(a/r)}=o_*(1).
\end{equation}
For approximations not close the sum is at most
$t\exp(-2LXe^{-V})$. For close ones with $\Delta\ne0$ and
$u\ge\max(L_0 V,\log q)$, its contribution is
$\ll\sum_{u\ge L_0 V}e^{3u}\exp(-2Lue^{-V})$ by \cref{end}.
Among the rest (including $\Delta=0$), for each $q$ there are
$O(q^2 e^{L_0 V+2})$ possible pairs of fraction and frequency,
since $r|\Delta|\le e^{L_0 V+1}q$. For $q\ge e^V$ sum
$O(e^{L_0 V+2}q^{2-2Le^{-V}})$ by \cref{high}.
For $2\le q<e^V$ the divisor $1$ gives
$\norm{a/r}\ge1/(2q)$, enough for all $O(e^{(L_0+4)V})$ terms.
Finally if $q=1$, $1\le r|\Delta|\le e^{L_0V+1}$, so
\[
   e^{-(L_0+6)V}\le d_*|\Delta|\le 1/2.
\]
Use the term $d_*$ and the choice of $A$ to finish \eqref{Lone}.

Take $L$ independent sums of uniformly chosen subsets of $B$,
counting each subset separately, and add them modulo
$r$. The Fourier coefficient at $a$ has modulus
$\prod_{d\in B}|\cos(\pi ad/r)|^L\le e^{-2L E_B(a/r)}$, using
$|\sin(\pi x)|\ge 2\norm{x}$. By \eqref{Lone} and inversion each
residue occurs. Thus for any integer $y'$ with
$\lambda t/2\le y'\le t$ there is an integer
$S=\sum_{d\in B}c_d d\equiv y'\bmod r$, with $0\le c_d\le L$.
Now $S\ll Lr<\lambda t/2$ by \eqref{reserve} for $V_0$ large enough
in terms of $\lambda$. Giving $r$ the coefficient $(y'-S)/r$
represents $y'$ with all coefficients between $0$ and $Z$.

\section{Squarefree coefficients and the density lower bound}\label{sec:lift}
I need a bounded shift in the coefficients that is fixed before $V_0$
is chosen. The size of the auxiliary product need not be uniform in
$V_0$, but its largest prime factor must be controlled.

\begin{lemma}\label{shift}
For fixed $F\ge1$ and fixed $B>0$ there is an integer $a_0\ge0$
such that, for every sufficiently large $v$, some squarefree $m$
coprime to $F$ with all prime factors below $e^v$ satisfies
\[
        [a_0,a_0+\lceil e^{Bv}\rceil]\cap\Z\subseteq\Sp(m).
\]
\end{lemma}
\begin{proof}
Fix a prime $p_0\nmid 2F$ and an integer $s>B+1$.
List the primes not dividing $2Fp_0$ in increasing order and group
them into consecutive blocks of $s$ primes. Let $w_j$ be $p_0$
times the product in block $j$. These squarefree numbers increase
and $w_j\asymp_{s,F,p_0}(j\log(2j))^s$. There is a fixed integer
$g\ge1$ such that
\[
             w_j\le g+\sum_{i<j}w_i\qquad(j\ge1).
\]
Thus the sums of subsets of the first $J$ weights, from zero to
their total, have successive gaps at most $g$. This follows by
adjoining a translated copy at each step. For large $v$ one can
take $J$ so that all primes used are below $e^v$ and
$w_J>2e^{Bv}$: take the last complete block below $e^v$ and use
the prime number theorem on $(e^v/2,e^v)$.

There are infinitely many pairs $(b,b+2)$ of squarefree integers
with both entries coprime to $2Fp_0$. Indeed at each prime dividing
$2Fp_0$ avoid $0,-2$ modulo that prime and at every other prime
$q$ avoid $0,-2$ modulo $q^2$. The finite sieves have densities
bounded below by a positive constant, by the Chinese remainder
theorem and convergence of $\sum q^{-2}$. Among $b\le Y$ the
conditions at primes $q>H$ beyond the fixed primes exclude at most
$2Y\sum_{q>H}q^{-2}+O(\sqrt{Y+2})$ entries. Take $H$ large and then
let $Y$ grow.

Fix $g$ disjoint such pairs with $b>1$. Their entries differ from
every $w_j$ by divisibility by $p_0$. Choosing one entry from each
pair and optionally $1$ gives every integer from $a_0$ to
$a_0+2g+1$, where $a_0$ is the sum of the smaller entries.
Adding subsets of the weights now gives the required interval.
Take $m$ to be the least common multiple of the pair entries and
the first $J$ weights. All prime factors of the fixed entries are
below $e^v$ once $v$ is sufficiently large.
\end{proof}

For a real $y\ge1$ put $n_{\le y}=\prod_{p\le y}p^{v_p(n)}$.
The next statement retains the size information in the construction.
\begin{proposition}\label{confined}
There is an absolute $C>1$ such that for any fixed $0<\lambda\le1$
and fixed $F\ge1$, the following prescriptions on $n_{\le t}$ have
total density $\gg_{\lambda,F} A(t)^{-1}$: the prescribed integer $w$
is squarefree, coprime to $F$, at most $t^C$, and
$[\lambda t,t]\cap\Z\subseteq\Sp(w)$.
\end{proposition}
\begin{proof}
Apply \cref{shift} with $B=4A+11$, where $A$ is the fixed
constant in the Fourier argument, and with $v=V_0$. The coefficient
range contains $[a_0,a_0+Z]$ since $V<2V_0$. Prescribe
$n_{<e^V}=m$, using strict inequality in the prime cutoff here.
Its probability is
$m^{-1}\prod_{p<e^V}(1-1/p)$, bounded below in terms of $F,V_0$
as $m$ is fixed once $V_0$ is chosen. All primes of $F$ are below
$e^{V_0}$ for large $V_0$.

For $\lambda t\le y\le t$ integral, set
\[
               y'=y-a_0\left(r+\sum_{d\in B}d\right),
\]
where $B$ again denotes the Fourier test set. As $a_0$ is independent
of $V_0$ and the parentheses are $O(r)$, \eqref{reserve} gives
$y'\ge\lambda t/2$ for sufficiently large $V_0$. Represent $y'$ as
above and add $a_0$ to each coefficient. Each new coefficient is a
sum of distinct divisors of $m$. Multiply that set of divisors by
the corresponding divisor of $n_0$. Distinct groups cannot intersect:
$(m,n_0)=1$ makes the two components of a divisor of $mn_0$ unique.
The same $w=mn_0$ works throughout the interval. It is squarefree
and $w\le t^C$ for some absolute $C$, since $M\le t^{0.0001}$,
the number of extra primes is an absolute constant, each is at most
$t$, and the fixed $m$ is below $t$ eventually.

All extra primes lie above the core windows and below $t$.
Given the core and earlier draws, the marginal probability of a
particular extra prime $p$, averaging over its new endpoint if
applicable, is $\ll1/p$. This is immediate for
high tests. For the other draws the width of the log window is $V$,
its reciprocal mass is $\asymp V/X$, and each $p$ belongs to at most
two such windows as the endpoint varies over $\gg X/V$ choices.
Thus each unordered set of the fixed number $s$ of extras has total
probability $\ll s!\prod_p(1/p)$, allowing all assignments.
For fixed $n_j$ the number of core orderings is at most $\prod n_j!$.
Distinct vectors of window counts are distinguished by the core set.

For $e^V\le p\le t$ prescribe one copy of each prime of a
successful set $S$ and no other primes in this range. By independence
and Mertens' theorem the density is
\[
 \prod_{e^V\le p\le t}(1-1/p)\prod_{p\in S}\frac1p
        \gg \frac VX\prod_{p\in S}\frac1p .
\]
These events are disjoint, and independent of the small prime step.
For each admissible vector of counts, the successful ordered draws
have probability bounded below. Their core normalization contributes
$\asymp(\log 2)^k$, since $n_j\le j$ and the window errors are
summable even with that weight. More explicitly, for a given profile
the probability assigned to a single successful set is at most
\[
 C\,(\log 2)^{-k}\left(\prod_j n_j!\right)\prod_{p\in S}\frac1p .
\]
Summing this over successful sets for that profile gives at least
the probability of success. After multiplication by the Mertens
factor and summation over profiles the total density is
\[
 \gg_{\lambda,F} \frac VX(\log 2)^k
      \sum_{\text{admissible }(n_j)}\frac1{\prod_j n_j!}
 \gg_{\lambda,F} \frac VX(e\log 2)^k k^{-3/2}
\]
by \cref{walk}. Since $2^k=\epsilon X/V$ and
$\log_2(e\log 2)=1-\delta$, this is
$\gg_{\lambda,F} X^{-\delta} K^{-3/2}$, since $V_0$ is now fixed.
\end{proof}
\begin{proof}[Proof of \cref{main}]
Impose in addition that $p^2\nmid n$ for every prime $p>t$.
This costs the factor $\prod_{p>t}(1-1/p^2)=1-o(1)$.
Indeed finite sets of conditions are independent by the Chinese
remainder theorem, and the upper density of the remaining exceptions
is at most the tail of $\sum_p p^{-2}$. The same argument gives the
existence of all squarefree densities used here. The conditions of
\cref{confined} imply simultaneous representation, which
in turn implies representation of $t$. Apply the upper bound in
\cref{sec:upper}.
\end{proof}

\paragraph{Choice of constants.}
The walk restrictions determine $C_0,C_1,C_2$ and hence permit a fixed
$\epsilon$. With $\eta$ fixed, choose $\xi$ and then $\tau$ as in
\cref{sec:high}. The bounds for the good endpoints, the exponents in the
test probabilities, $L_0$, the numbers of tests and $A$ can now all
be fixed independently of $V_0$. For instance,
$2^k\log H\ge\eta\epsilon X/2$ and $H^2e^{-V}\le e^{-(1-2\eta)V}$.
Next fix $V_0$ large enough for the accumulated error probabilities
to leave positive probability, for the sum in \eqref{Lone} to be
below one, and for the conditions involving $\lambda,F$. Only after
this choice is $t$ sent to infinity.

\section{Power-sized shortfalls}\label{sec:gap}
\begin{proof}[Proof of \cref{gap}]
Take $C$ from \cref{confined} and choose
$\alpha_0\in(1/2,1)$ so close to one that
$2C(1-\alpha_0)<\alpha_0$. Fix
$\alpha_0<\alpha<\alpha'<\beta'<\beta<1$. Set $G=t^\alpha$.
Use primes satisfying
\[
            t^{\alpha'}<p<t^{\beta'},\qquad
            \dist(t,p\Z)>2G .
\]
Their reciprocal mass is $\log(\beta'/\alpha')+o(1)$.
Indeed each excluded prime divides some integer between $t-2G$ and
$t+2G$, and each such integer has at most one prime factor exceeding
$t^{\alpha'}$ for large $t$. The excluded mass is $O(Gt^{-\alpha'})$.

For each allowed $p$ take $T=\lfloor t/p\rfloor$ and use
\cref{confined} with $\lambda=1$ at $T$. For every
resulting prescription $n_{\le T}=w$ impose $n_{\le 2t}=pw$.
Here $T<p$ and eventually $T$ exceeds all prime factors of $F$.
The added conditions multiply the density by
\[
                 \frac1p\prod_{T<q\le2t,\ q\ {\rm prime}}(1-1/q)
                 \asymp_{\alpha',\beta'}\frac1p,
\]
since $\log T\asymp_{\alpha',\beta'} X$. Require also that the
remaining part of $n$ be squarefree, at cost
$\prod_{q>2t}(1-1/q^2)=1-o(1)$, with $q$ prime.
The prescriptions are disjoint across $p$ because $p$ is the largest
prime factor of $n_{\le2t}$. As $A(T)\asymp_{\alpha',\beta'} A(t)$,
summing gives density $\gg_{\alpha,\beta,F} A(t)^{-1}$.

Now $pT\in\Sp(n)$ and $t-pT<p<t^\beta$. On the other hand every
sum not exceeding $2t$ belongs to $p\Z+[0,\sigma(w)]$, where
$\sigma(w)=\sum_{d\mid w}d$. But
\[
       \sigma(w)\le w^2\le T^{2C}\le t^{2C(1-\alpha')}<G .
\]
This excludes the whole closed interval $[t-G,t+G]$. For the reverse
bound, the shortfall condition implies a hit in $[t/2,t]$ for large
$t$, so the upper estimate of \cref{sec:upper} applies.
\end{proof}

\section{An extension to power intervals}\label{sec:power}
For fixed $0<\alpha<1$ let $D_{\alpha,F}(t)$ be the natural density of
squarefree $n$ coprime to $F$ representing all integers in $[t^\alpha,t]$ as
subset sums of $\Div(n)$. Use $\omega$ from \cref{mult}.
\begin{theorem}\label{power}
For fixed $\alpha,F$ as above,
\[
 X^{-\delta}K^{-3/2-\omega}\ll_{\alpha,F}D_{\alpha,F}(t)
 \le d_t\ll X^{-\delta}K^{-3/2}.
\]
\end{theorem}
\begin{proof}
I use the construction of \cref{main}, not just the density
conclusion. A separate set of translating primes prevents collisions
between the initial representation and the divisors that extend it.

\paragraph{The base representation.}
Put $T=\lfloor t^\alpha\rfloor$ and $x=\log T$.
Perform the lower-bound construction with $T$ in place of $t$,
$\lambda=1/2$, and the given $F$. Thus the core parameters $k,V,D$
are computed with $x$ in place of $X$, so $D=\epsilon x$;
retain $X=\log t$ and $K=\log X$ for the final estimate.
Take $\epsilon<10^{-4}$. Call the primes of $n_0$ outside the
core the base extras. The integer $m$ from \cref{shift} with $B=4A+11$
already realizes every coefficient in
$[a_0,a_0+Z_2]$, where $Z_2=\lceil\exp(40V_0)\rceil$.
Thus $mn_0$ represents every integer in $[\lceil T/2\rceil,T]$. All subsequent primes must be distinct from each other and
from those already drawn.

\paragraph{A mesh with a distinguishing prime.}
I construct new divisors $d$ such that, for every
$y\in[0.8x,\log t]$, some one of them satisfies
\begin{equation}\label{newmesh}
                 y-3V\le\log d\le y .
\end{equation}
Each consists of a core divisor, one new translating prime, and some
of the subsequent shift primes.
Select one core divisor from every third occupied bin, in increasing
order of bin index, using the choices of \cref{bins}. Their
logs are at least $2V-1$ apart, and their number is $\gg x/V$.
Let $A$ be the union of intervals $[\log d,\log d+V]$ for these
core divisors. Thus $|A|\gg x$ in Lebesgue measure and
$A\subseteq[0,0.001x]$ for large $t$.
For each following random translate add to its prime log an independent
uniform variable in $[0,\gamma]$, with $\gamma$ specified below. These
auxiliary displacements are discarded at the end.

First draw a sufficiently large fixed number $R=R(\alpha)$ of translating
primes, with log in $[0.1x,(2/\alpha+1)x)$, using $\gamma=1$.
Start with the union of the $R$ individual translates of $A$,
not with $A$ itself. For any $y\in I_0=[0.6x,2x/\alpha]$ the set
$y-A$ consists of $\gg x/V$ disjoint intervals of length $V$ inside
the drawing window. Even after trimming one unit at each end, each
has reciprocal prime mass $\gg_\alpha V/x$ by the prime number
theorem. Thus one translate covers $y$ with probability $\gg_\alpha 1$.
By integration and Markov's inequality, for any fixed $\zeta>0$ the
uncovered length in $I_0$ is at most $\zeta x$ with probability
at least $3/4$ if $R$ is large enough.

For $j=0,\ldots,J-1$ set
\[
 J=\lceil\log_2(3\log x)\rceil,\qquad
 b_j=\lceil(3/2)^j\rceil,\qquad B_j=b_{j+1}-b_j ,
\]
using the same definition for $b_J$.
Take one shift prime with log in
$[D2^{-b_{j+1}},D2^{-b_j})$ and displacement width $\gamma_j=2^{-j-1}$.
These are disjoint unions of $B_j$ core windows.
Here $b_J=O(k^{\log_2(3/2)})=o(k)$.
Write $s_j$ for the displaced log, and add to the current union
its translate by $s_j$. The new union still uses exactly one initial
translating prime per representation of a point. Remove
$D2^{-b_j}+1$ from the left of $I_j$ to form $I_{j+1}$. The final
interval contains $[0.7x,2x/\alpha]$.

The density of $s_j$ is $\ll 2^{j+1+b_{j+1}}/D$: any unit log
interval in the window has mass $O(2^{b_{j+1}}/D)$, the window
mass is bounded below, and the displacement density is at most $2^{j+1}$.
If $E_j$ denotes the length uncovered on $I_j$, the point and its
shift-preimage must both lie in the old uncovered set for a hole to
survive on $I_{j+1}$. Consequently
\[
 \E(E_{j+1}\mid\text{past})\ll 2^{j+1+b_{j+1}}E_j^2/D.
\]
With conditional error at most $1/(10(j+1)^2)$ this gives
$z_{j+1}\le L_j z_j^2$, where $z_j=E_j/x$ and
$L_j=C(j+1)^2 2^{j+1+b_{j+1}}/\epsilon$.
Since $\sum_{j\ge0}2^{-j-1}\log L_j$ converges, choosing
$-\log\zeta$ larger than this sum by two gives
$z_j\le\exp(-2\cdot2^j)$ on success. Thus $E_J<1$ with probability
bounded below. Repetitions involving new slots cost $o(1)$ by the
atom bounds and $b_J=o(k)$.
Every $[y-1,y]$ in the asserted range then meets the union. Subtract
the initial offset in $[0,V]$ and both types of displacements, totalling
at most $V+2$, to obtain \eqref{newmesh}. The successful prime lists
alone have probability at least the joint success probability with
the displacements.

\paragraph{Joining intervals without repeating a divisor.}
Let $c=2(a_0+1)$. Choose the first new $d_1$ by \eqref{newmesh}
at $y=\log(T/(4c))$. While $Z_2d_i<t$, choose the next divisor
at $y=\log d_i+5V$. This is below $\log t$ since $Z_2>e^{5V}$.
Consecutive ratios are between $e^{2V}$ and $e^{5V}$; the list
terminates. All query points lie in the required range for large $t$.

For an interval $[l,h]$ already represented, adding the option of
using $d$ times a divisor subset of $m$ gives the entire interval
$[l,h+(a_0+Z_2)d]$ provided $h-l\ge\max(1,a_0)d$. Indeed the allowed
translations include zero and every $jd$ for $a_0\le j\le a_0+Z_2$.
The inequality holds initially by the choice of $d_1$,
and thereafter by $Z_2\ge c e^{5V}$, increasing $V_0$ in terms of
$F$ if needed. The blocks $d_i\Div(m)$ are disjoint by coprimality
and distinct $d_i$, and are disjoint from $\Div(mn_0)$ by the
translating prime. This proves coverage through $t$.

\paragraph{Counting the extra descriptions.}
The base extras and $R$ translating primes are above the core windows;
their combined number is fixed and hence their assignments cost a
constant. For each of the $J$ shift slots its window contains exactly
one shift and
\[
 B_j+O((1+b_{j+1})^{2/3})
\]
core primes by the two endpoint bounds in \cref{walk}. For
a successful set the number of shift assignments is therefore
$O(\prod_{j<J}B_j)$, since
$\sum_j (1+b_{j+1})^{2/3}/B_j<\infty$.
Indeed one successful description bounds the actual number of available
primes in each window, regardless of which one is selected as the shift.
After the shift assignment the profile is determined, and there are
at most $\prod_i n_i!$ core orderings.

To account for possibly different profiles giving the same set $S$,
weight a successful ordered list by
$\prod_{p\in S}(1/p)/\prod_i n_i!$. Its total weight over descriptions
of $S$ is $\ll_\alpha(\prod_{j<J}B_j)\prod_{p\in S}(1/p)$.
Conversely for each admissible profile the total weight is
\[
 \gg_\alpha \frac{(\log 2)^k}{\prod_i n_i!}
                 \prod_{j<J}(B_j\log 2).
\]
Indeed the conditional probabilities of the base extras, after averaging
over endpoints, are $O(1/p)$ as before; the new fixed slots have the
same bound. The shift masses are $B_j\log 2+O(2^{b_J}/D)$ by Mertens'
theorem, so their product is asymptotic to $\prod_{j<J}(B_j\log 2)$.
Joint success has probability bounded below for each profile.
This proves the claimed weight inequality.

Prescribe the same small part $m$ as before, one copy of each
prime in the successful set and no other prime in the log range
$[V,(2/\alpha+1)x]$, so that the Mertens factor remains
$\gg_\alpha V/x$. Require squarefreeness also above this range, at cost $1-o(1)$.
Sum the weights over profiles and divide out the assignment bound.
This gives
\[
 D_{\alpha,F}(t)\gg_{\alpha,F}
       \frac Vx(e\log 2)^k k^{-3/2}(\log 2)^J
 \asymp_{\alpha,F} X^{-\delta}K^{-3/2-\omega}.
\]
The upper bound follows by inclusion. This argument does not
show that the extra factor $K^{-\omega}$ is necessary.
\end{proof}

\section{The walk conditioned above a fixed barrier}\label{sec:bridges}
I now turn to \cref{profile}. I return to the blocks of
\cref{sec:upper}, with the same two choices for the padding.
I use the mean-one law for the counts, keeping all conditional label
laws unchanged. For integers $h$ and $m\ge\max(0,-h)$ put
\[
           \mathcal B_{m,h}=\{S_k=h,\ \min_{0\le j\le k}S_j\ge-m\}.
\]
It is convenient to use nested barriers here rather than to condition
directly on the value of the minimum. The two orientations of the
walk correspond to reading primes in opposite orders. In
\cref{sec:local,sec:finish} I use the orientation
starting at the large primes for the column estimates, while the
fine structure of each family is described from the small-prime end.

\begin{lemma}\label{kernel}
Let $p_n^+(x,y)$ refer to steps $1-\operatorname{Pois}(1)$ killed
below zero. For fixed nonnegative integers $x,y$,
\[
 n^{3/2}p_n^+(x,y)\longrightarrow
       \frac{(y+1)c_{x+1}}{\sqrt{2\pi}},
 \qquad c_j=[w^j](1-we^{1-w})^{-1}>0.
\]
\end{lemma}
\begin{proof}
Reverse the path and add one to all heights. It now has steps
$\operatorname{Pois}(1)-1$, starts at $a=y+1$, ends at $x+1$,
and stays strictly positive. For this walk $Y$ let $\sigma$ be the
first visit to zero and put $f_n(a)=\Prob_a(\sigma=n)$. Since
downward steps have size at most one, the generating function of
$\sigma$ is $b(z)^a$ with $b=z\exp(b-1)$: condition on the first
step from one and use the strong Markov property for successive
descents. Lagrange inversion gives, for $n\ge a$,
\[
 f_n(a)=\frac an e^{-n}\frac{n^{n-a}}{(n-a)!}
          \sim\frac a{\sqrt{2\pi}\,n^{3/2}}.
\]
Let $P_n(w)=\E_a[w^{Y_n}\ind_{\{\sigma\ge n\}}]$. Killing paths
that have already hit zero gives
$P_n=f_n(a)+we^{1-w}P_{n+1}$. Iterating and taking the coefficient
at $x+1$ proves the formula by a finite sum. For positivity,
$c_1=e$; from height one a last step to any fixed positive height
has positive probability.
\end{proof}

Read the block counts from the large-prime end as
$C_i=n_{k-i}$, $0\le i<k$. Put $L_i=\sum_{j<i}C_j$, $N=L_k$,
$h_t=k-N$ and $r_i=1+\min(i,k-i)$. On $\mathcal B_{m,h}$ one has
$L_i-i=S_{k-i}-h$ and $h_t=h$. Define
\[
            a_{m,h}=\frac{(m+h+1)c_{m+1}}{\sqrt{2\pi}}.
\]
\begin{lemma}\label{ends}
Under $\Prob_1$, $k^{3/2}\Prob_1(\mathcal B_{m,h})\to a_{m,h}$.
Given $\mathcal B_{m,h}$, the counts in any fixed number of blocks
at both ends converge jointly to two independent infinite sequences.
The least positive integer $A$ satisfying
\begin{equation}\label{good}
 |h_t|\le A,\qquad C_i\le A r_i^2\ (i<k),\qquad
 L_i-i\ge 4\log_2 r_i-A\quad(0\le i\le k)
\end{equation}
is tight.
\end{lemma}
\begin{proof}
Apply \cref{kernel} from $m$ to $m+h$. For the initial
small-prime segment start at $m$ and use steps $1-n_j$; for the
terminal large-prime segment start at $m+h$ and use steps $C_i-1$.
Relative to independent mean-one Poisson counts on the two segments
of lengths $s,b$, the density on survival, with respective end
heights $x,y$, is
\[
       \frac{p_{k-s-b}^+(x,y)}{p_k^+(m,m+h)}
       \ \longrightarrow\
       \frac{c_{x+1}}{c_{m+1}}\frac{y+1}{m+h+1}.
\]
It is zero off survival. The bound \eqref{killed} gives an integrable
majorant $O_{m,h}((1+x)(1+y))$ for fixed lengths and large $k$.
Thus the restrictions converge in total variation, and the product
form proves independence. Consistency follows by projection.

Adding a single count in the Poisson formula shows that
$\E_1[n_j\mid\mathcal B_{m,h}]\ll_{m,h}1$ uniformly in $j$: before
the addition the walk must stay above the same barrier and finish
at $h+1$. This gives the count bound in probability after summing
$r_i^{-2}$. Splitting the killed walk at $k-i$ gives
\[
 \Prob_1(m+S_{k-i}\le H\mid\mathcal B_{m,h})
          \ll_{m,h}(1+H)^3 r_i^{-3/2}\qquad(H\ge0).
\]
Take $H=m+h+4\log_2 r_i$ and sum away from both ends.
The resulting tail tends to zero; on the remaining indices survival
suffices after enlarging $A$.
\end{proof}

\section{Local statistics of divisors}\label{sec:local}
First consider deterministic arrays satisfying \eqref{good} for a
common $A$, converging at both ends:
\[
 C_i\to c_i,\qquad C_{k-1-i}\to b_i,\qquad h_t\to h,\qquad
 \rho_t\to\rho .
\]
The count coordinates and $h_t$ are eventually constant at any
fixed depth. The padding $\rho_t$ need only converge.
I describe independent random environments at the two ends, with
the arrays held fixed.

\paragraph{Large primes.}
In this section $c_i$ denotes a limiting count, not the kernel
coefficient in \cref{kernel}. For each of the $c_i$ slots
of block $i$ take independent weights
$Z_\nu$ of density
\[
 p_i(z)=\frac{\ind_{\{2^{-i-1}<z<2^{-i}\}}}{\ell z}.
\]
Order the slots by increasing block index, then in any fixed order.
The series of weights converges absolutely by \eqref{good}.
Given these weights let $\mu_Z$ be the conditional law of
$\sum_\nu \varepsilon_\nu Z_\nu$ for independent fair bits. Put
\[
 H_\epsilon(Z)=\mu_Z([1-\epsilon,1+\epsilon])/(2\epsilon).
\]
I will prove that $H_\epsilon$ has a limit $H$ in every finite
$L^p$ as $\epsilon\downarrow0$. This is a random density at a
specified point, not just a density at almost every point.

\paragraph{Small primes.}
Measure distance backwards from the padded end. Use $b_i$ independent
uniform positions in $[i,i+1)$, giving label 1 in $[0,\rho)$ and then
the successive primes in increasing order with lengths $1/(\ell p)$.
Write $R^{(t)}$ for the higher
prime powers denoted by $R$ in \cref{sec:upper}, and $R$ for
the independent product of all higher jumps without
the cutoff $t$, finite almost surely since their means are summable.
Here $Z_{p,m}$ denotes the independent Poisson variable of
mean $1/(mp^m)$ in the construction of $R$, for $m\ge2$.
The divisor count of $R$ has moments of every fixed order: bound it by
$\prod_{p,m}(m+1)^{Z_{p,m}}$ and use the Poisson formula.
Let $B_m$ be $R$ times the labels in the first $m$ small-end blocks,
and $D_m=\sum_{i<m} b_i$. For a nonnegative continuous compactly
supported function $f$ on $\mathbb R$ put
\[
 W_m(f)=2^{-D_m}\int_{\mathbb R}
 \left(1-\exp\left\{-\sum_{d'\mid B_m}f(x+\log d')\right\}\right)dx,
 \qquad W(f)=\lim_{m\to\infty}W_m(f).
\]
The sequence is nonincreasing: adjoining a label $p$ gives at most two
translated copies, since $1-e^{-x-y}\le(1-e^{-x})+(1-e^{-y})$.
Thus $0\le W_m(f)\le\#\Div(R)\int f$. In particular this expression
retains a whole group of nearby divisors even if they arise from
only one large-prime product.

\begin{theorem}\label{joint}
For deterministic arrays as above the random point measures
$\Pi_t=\sum_{d'\mid n_t}\delta_{\log(d'/t)}$ converge in law locally
on $\mathbb R$. Their limit $\Pi$ has Laplace functional
\begin{equation}\label{laplace}
 \E \exp(-\Pi f)=
 \E\exp\{-e^{B_{\rm M}}2^{\rho-h}H W(f)\}.
\end{equation}
Here $\Pi f=\int f\,d\Pi$. The convergence is joint with the
environments at fixed depths
(normalized large logs, small labels and jump product); the expression
inside the last expectation is the conditional Laplace functional
given both limiting environments. In particular the limit is stationary.
\end{theorem}

\subsection{Independent rows and rank changes}
For slot $\nu$ numbered from one, put $i(\nu)$ equal to its zero-based
block index. By Mertens' estimate and the prime number theorem the log
of its label is at most $C X2^{-i(\nu)}$ and hits any fixed-length
interval with probability $O(2^{i(\nu)}/X)$. These statements allow
padding of length at most two. At a fixed block $i$, if $z_t\to z$
away from the two endpoints of the support of $p_i$, the measure of
$\log p-Xz_t$ multiplied by $X$ tends vaguely to $p_i(z)\,dx$.
Indeed inside the support the log interval $Xz_t+[A',B']$ has
probability $(B'-A'+o(1))/(\ell Xz_t)$ by partial summation of the prime
number theorem on a fixed multiplicative interval. Outside the closed
support the limit is zero. Partial prime labels at block boundaries
are harmless. The normalized log itself converges to $Z_\nu$.
These estimates apply independently at finitely many specified slots.

Take $r$ rows of independent fair bits, one column per slot.
A pivot is a column increasing the real rank of the preceding columns.
A $q$-dimensional subspace of $\mathbb R^r$ contains at most $2^q$
binary vectors: project onto $q$ independent coordinates. Equality
forces every remaining coordinate to be identically zero or a copy
of a projected coordinate on that space. Indeed a linear form taking
only values zero and one on the whole binary cube is zero or a coordinate.

Write $z_1<\cdots<z_p$ for the pivot slots among $N$ trials, and
append $z_{p+b}=N+b$ for $1\le b\le r-p$. The probability of this
pattern is at most
\begin{equation}\label{rankprob}
                       2^{-\sum_{j=1}^r(z_j-j)} .
\end{equation}
Each nonpivot at current rank $q$ costs at most $2^{q-r}$, giving
the formula on multiplying. The same calculation works for infinitely
many columns stopped at full rank. If a run of nonpivots lies in a
space with strict inequality in the cube bound, each such step gains
an extra factor at most $1-2^{-r}$.

For fixed shifts of the $r$ targets, the probability over the labels
that all row log sums fall in specified intervals of bounded length
is at most
\begin{equation}\label{detbound}
            C_r\prod_{j=1}^p (2^{i(z_j)}/X).
\end{equation}
Constants may also depend on the length bound. Expose all nonpivots,
select $p$ independent rows and invert the binary pivot minor; the
inverse norm is bounded in terms of $r$ alone. The permitted pivot
logs lie in a product of bounded intervals. The bound also holds when
the shifts are logs of fixed divisors of $R$, conditioning on $R$.
Multiplying \eqref{rankprob} and \eqref{detbound} by the number $2^{rN}$
of row arrays, using $2^N\asymp_A X$, gives an upper bound
\begin{equation}\label{cost}
 C_{r,A}\prod_{j=1}^p 2^{i(z_j)-z_j}.
\end{equation}
Indeed each appended pivot contributes $2^{-N+O_r(1)}$ to
\eqref{rankprob}, leaving a factor $(2^N/X)^p=O_{r,A}(1)$
after the $p$ actual pivots are integrated out. The sum of the one-slot weights is bounded, since
\[
 \sum_{\nu:i(\nu)=i}2^{i-\nu}\le2^{i-L_i}\le 2^A r_i^{-4}.
\]
In particular the total with any pivot in blocks $J\le i<k-m$
is $O_{r,A}(J^{-3}+m^{-3})$ for $J,m\ge1$.
All statements about labelled tuples permit multiplicities.

\paragraph{The limiting density.}
Apply the infinite version to $r$ draws from $\mu_Z$. They reach
full rank almost surely. With the bits fixed and full rank, their
joint law after averaging the $Z_\nu$ has a continuous density at
$\mathbf 1=(1,\ldots,1)$, also if weighted by a bounded continuous
function of finitely many $Z_\nu$. In fact after the pivots one
finds another independent minor almost surely, so the remaining
sum gives zero mass to pivot boundary hyperplanes. Solve for the
pivots, multiply their densities by the reciprocal absolute determinant,
and average over the other variables. The resulting density is bounded
by $C_r\prod_{j\le r}2^{i(z_j)}$ times the supremum of the weight.
Together with \eqref{rankprob} this is summable as in \eqref{cost},
now using $L_i-i\ge4\log_2(1+i)-A$ in the left limit.
Thus every mixed moment $\E\prod_{j\le r}H_{\epsilon_j}$ tends to
the same finite value as all widths go to zero, independent of their
relative sizes. Expanding even powers of the difference proves the
$L^{2r}$ Cauchy property. With a cylinder weight the same calculation
identifies the weighted joint density at $\mathbf1$ as the weighted
moment of $H^r$. Restricting to full rank by the first $J$ blocks
costs $O_{r,A}(J^{-3})$ in this density calculation.

\subsection{Families of divisors}
Fix the number $m$ of reserved small-end blocks. Denote the finite
versions of $D_m,B_m$ by $D_{t,m},B_{t,m}$. There is one family
for each binary row on the first $N-D_{t,m}$ slots. If its product
is $q$, the family contributes the points
$\log(qd'/t)$, $d'\mid B_{t,m}$. Let
\[
 V_q=1-\exp\left(-\sum_{d'\mid B_{t,m}} f(\log(qd'/t))\right).
\]
Here $q$ indexes a row even if two rows have the same product.
The product of $1-V_q$ is the desired exponential unless labels
outside the reserved blocks repeat, equal 1 or divide $B_{t,m}$.
The limsup probability of such an exception tends to zero as
$m\to\infty$. In fact the maximal atom in the $i$-th block from
the small end is $O(\exp(-c2^i))$ for large $i$, with at most
$O_A((i+1)^2)$ labels. A prime can meet only adjoining blocks,
and the jump product $R$ is finite almost surely. This argument
is needed only for the bounded exponential, not to discard an
exceptional event inside a high moment.

For $r\ge1$ let $T_r(t,m)$ be the sum of $\prod_{j=1}^r V_{q_j}$
over ordered distinct prefix rows. For any bounded nonnegative
continuous cylinder weight $G$ of the two environments, use its
finite version $G_t$, with discrete topology on prime labels and $R$.
I claim
\begin{equation}\label{fact}
 \lim_{m\to\infty}\limsup_{t\to\infty}
 \left|\E[G_t T_r(t,m)]-
 \E[G(e^{B_{\rm M}}2^{\rho-h}H W(f))^r]\right|=0 .
\end{equation}

\paragraph{Early full rank.}
First restrict to tuples having full rank by the end of the first $J$
blocks. For fixed $m,J$ and sufficiently large $k$ this implies the
prefix rows are distinct. Average independent fair rows on the prefix
and multiply by $2^{r(N-D_{t,m})}$. Conditional on the small labels
and jumps the common test function of a translated log is
\[
 v_m(x)=1-\exp\left(-\sum_{d'\mid B_m}f(x+\log d')\right).
\]
To justify the limit, first fix $R$ and couple the finite small labels
by their uniform coordinates, so they eventually equal their limits.
Also couple the binary columns on the growing prefix by one infinite
array. Every fixed leading block stabilizes, and the total remaining
normalized log beyond block $I$ is bounded by
$O_A((1+I)^2 2^{-I})$. Thus all nonpivot normalized sums converge
under quantile coupling of the large-prime labels. For the fixed
invertible pivot matrix $P$, let $b_t$ be the vector of nonpivot
normalized sums. Center the normalized pivots at
$P^{-1}(\mathbf1-b_t)$. Almost surely no limiting coordinate lies
on a density boundary by the second minor argument. The local prime
estimate, in product form, therefore gives, after multiplication by
$X^r$, the pivot densities at the limiting centers times
\[
              |\det P|^{-1}\left(\int_{\mathbb R}v_m(x)\,dx\right)^r .
\]
Indeed the change in the unscaled log coordinates is the linear map
$P$; on bounded integration sets the large-end cylinder weight tends
to its value at the solved normalized pivots. For fixed $m$ and
fixed jumps all integration sets are bounded after recentering.
For domination, expand the product using
$V_q\le\sum_{d'\mid B_{t,m}}\ind_{\{\log(qd'/t)\in\operatorname{supp}f\}}$.
Each choice of shifts has the same bound \eqref{detbound}, and
$\#\Div(B_{t,m})\le2^{D_{t,m}}\#\Div(R)$, cancelling the loss from
the reserved slots after the prefix normalization. This also permits
averaging over $R$.

Finally $2^N/X\to e^{B_{\rm M}}2^{\rho-h}$. Combining the powers of
$2^{-D_m}$ with the integrals gives precisely $W_m(f)^r$.
The remaining pivot density with $G$ is the one in the calculation
of $H^r$, restricted to rank attained by $J$. Removing this restriction
from the limiting expression costs $O_{r,A,f,G}(J^{-3})$, uniformly
in $m$, since $W_m(f)\le\#\Div(R)\int f$.

\paragraph{Tuples not of early full rank.}
Expand each family hit into individual hits as above, this time
overcounting every divisor of $B_{t,m}$ by all descriptions as a
subset of the last $D_{t,m}$ slots times a jump divisor. Thus
\eqref{cost} applies to full rows with a factor at most
$(\#\Div(R))^r$. The factor from jump divisors is integrable by \eqref{jumps}.
A pivot in blocks $J\le i<k-m$ costs
$O_{r,A,f,G}(J^{-3}+m^{-3})$ in total expectation. If there is no
such pivot, all prefix columns lie in the same proper subspace
spanned by columns of the first $J$ blocks. A pair of identical row
coordinates is excluded by prefix distinctness. A zero row on the
prefix cannot contribute for fixed $m,R$ and large $t$, since the
small labels are then bounded and the window diverges. This remains
negligible after averaging over $R$ by the preceding domination.
In every other case the strict cube bound gives an extra factor
$(1-2^{-r})^{N-D_{t,m}-L_J}$, tending to zero at fixed $m,J$.
Summing \eqref{cost} proves the required error estimate.
Let $t$ grow, then $J$ and $m$ grow, using dominated convergence
for $W_m$. This proves \eqref{fact}.

\paragraph{Conditional inclusion-exclusion.}
One cannot assume that unconditional moments determine a point process.
Take a subsequential joint limit of the environments and the bounded
variable $\exp(-\Pi_t f)$, and call the conditional mean of its limit
given the environments $L$. Bonferroni's inequalities for
$\prod_q(1-V_q)$, multiplied by $G_t$, and \eqref{fact} give, with
$Z=e^{B_{\rm M}}2^{\rho-h}H W(f)$,
\[
 \E\left[G\sum_{r=0}^{2n+1}\frac{(-Z)^r}{r!}\right]
 \le\E[G L]\le
 \E\left[G\sum_{r=0}^{2n}\frac{(-Z)^r}{r!}\right].
\]
The bounded exponential error from repeated labels vanishes with $m$.
These inequalities for all nonnegative continuous cylinder weights
give the pointwise almost sure inequalities, by uniqueness of finite
measures on the product space. Now let $n\to\infty$ pointwise:
$L=e^{-Z}$. No exponential moment of $H$ is required.

The first-moment case of \eqref{cost} gives a uniform bound on the
expected count in each compact interval, hence local tightness.
The preceding argument identifies all joint subsequential limits by
their Laplace functionals (use a countable dense family and sums
of test functions). This proves \cref{joint}. Since translating
$f$ preserves $W_m(f)$, the limiting law is stationary. In particular
fixed endpoints have zero point mass, by local finiteness and Fubini.
Disjoint window counts are determined by taking $f$ constant on
each window and approximating at the boundaries.

\section{Rational correlations and a restriction on exact sums}
Keep the arrays deterministic and condition on both limiting
environments, denoted together by $\mathcal E$. Put
\[
 L=e^{B_{\rm M}}2^{\rho-h}H,\quad
 c=\lim_m2^{-D_m}\tau(B_m),\quad
 \Lambda=Lc,\qquad
 E_p=\lim_m v_p(B_m),
\]
where $\tau$ is the divisor function. Almost surely all labels after
some finite block are fresh primes: use the same summable collision
estimate as for finite families. Thus $c>0$ and all $E_p$ are finite.
For a reduced positive rational $q=a'/b'$ define
\[
 w(q)=\prod_{p\mid a'b'}\left(1-\frac{v_p(a'b')}{E_p+1}\right)_+,
 \qquad w(1)=1.
\]
Only primes present in the environment can occur with nonzero weight.

\begin{theorem}\label{correlation}
For bounded intervals $I,J$ on the log scale, almost surely,
\begin{align*}
 \E[\Pi(I)\mid\mathcal E]&=\Lambda |I|,\\
 \operatorname{Cov}(\Pi(I),\Pi(J)\mid\mathcal E)
 &=\Lambda\sum_{q\in\mathbb Q_{>0}}w(q)\,|I\cap(J-\log q)|.
\end{align*}
In particular, for $J=I+\log 2$ the conditional covariance is at
least $\Lambda |I| E_2/(E_2+1)$, even for disjoint intervals.
Further, with $\mathcal T$ the set of all convergent subsums of
$e^z$ over the points $z\le0$ of $\Pi$, one has
\[
 \dim_{\rm H}\mathcal T\le
 \min\{1,\Lambda\eta\}\quad\text{a.s.},\qquad
 \eta=\lim_{m\to\infty}\frac{\log\#\Sp(B_m)}{\tau(B_m)}.
\]
Consequently the conditional probability of $1\in\mathcal T$ vanishes
on $\{\Lambda\eta<1\}$. This is a necessary test, not a converse.
\end{theorem}

\begin{proof}
First I check the local summability needed for the covariance.
Write $A(T)=\sum_{|\log q|\le T}w(q)$. The right-end version of
\eqref{good} gives
$D_{i+1}\le i+1-4\log_2(i+2)+A-h$.
Fix $R$ and the labels up to depth $m_0$, and restrict to the event
that all later labels are fresh primes. For a finite initial factor
there are only finitely many possible initial ratios.
Each later slot contributes an exponent in $\{-1,0,1\}$ with weights
$1/2,1,1/2$. For terms whose last nonzero slot is in block $i\ge m_0$
from the small end, the sum of formal weights is at most
$C_{B_{m_0}}2^{D_{i+1}}$. After fixing all but the last nonzero
label, the log constraint has probability at most
$\min(1,C(T+1)2^{-i})$ by the prime interval bound. Here the freshness
indicator is dropped for the upper estimate, not conditioned on.
The expected contribution on the restricted event is therefore at most
\[
 C_{B_{m_0},A}\,2^{D_{i+1}}\min(1,C(T+1)2^{-i}).
\]
This is summable for fixed $T$. After division by $T\ge1$ it is
dominated by a summable sequence and tends to zero term by term.
Taking the countable union over initial data and using that a fresh
tail exists almost surely gives $A(T)<\infty$ locally almost surely
and $A(T)/T\to0$ in probability over environments. In particular,
on a deterministic subsequence $T_j\ge j$ tending to infinity,
$A(T_j)/T_j\to0$ almost surely.

For fixed environments, the law with exponent $LW_m(f)$ is a
Poisson process of centers of intensity $L2^{-D_m}$, each carrying
all the translates by $\log d'$, $d'\mid B_m$. It converges to the
conditional law in \cref{joint}. Indeed the exponents converge
and the mean counts on compacts are bounded. This construction also
holds with any fixed set of primes removed from every $B_m$, keeping
$D_m$ unchanged, since the corresponding functionals are again
nonincreasing. The conditional laws can be taken simultaneously for
these countably many finite deletions.

To pass second moments without assuming uniform integrability, choose
a uniform divisor $U_m$ of $B_m$ by choosing each prime exponent
independently and uniformly in its allowed range. Couple these choices
by one uniform variable per prime. The ratio sets
$\mathcal Q_m=\{d'/U_m:d'\mid B_m\}$ are then increasing once the
tail is fresh. For any fixed $q$ its probability of membership
converges to $w(q)$, by counting the admissible exponents prime by
prime. Hence the limiting ratio set $\mathcal Q$ is locally finite
in log coordinates, with expected count $A(T)$ on $[-T,T]$.
For a nonnegative bounded step test $f$ of bounded support, rooting
at a uniform divisor gives
\[
 W_m(sf)=2^{-D_m}\tau(B_m)s\int f(x)\,
 \E_U\left[\psi\left(s\sum_{q\in\mathcal Q_m} f(x+\log q)\right)\right]dx,
 \qquad
 \psi(y)=\int_0^1 e^{-vy}\,dv .
\]
This follows by writing $1-e^{-y}=y\psi(y)$; $\E_U$ averages only
the root. Pass to the limit by bounded convergence. Since
$0\le1-\psi(y)\le y/2$, the finite local first moment of $\mathcal Q$
allows expansion at $s=0$ through order two:
\[
 LW(sf)=s\Lambda\int f-
 \frac{s^2\Lambda}{2}\sum_qw(q)\int f(x)f(x+\log q)\,dx+o(s^2).
\]
The corresponding Laplace expansion gives the first two moments
(for the second use $(1-e^{-s\Pi f})^2/s^2$ and monotone convergence).
Polarization and $w(q)=w(1/q)$ give the asserted covariance.
A related void formula for any finite union of bounded intervals is
\[
 \Prob(\Pi(I)=0\mid\mathcal E)
 =\exp\left(-L\lim_m2^{-D_m}
           \left|\bigcup_{d'\mid B_m}(I-\log d')\right|\right).
\]
Indeed replacing $s\ind_I$ by the infinite penalty in $W_m$ costs
at most $e^{-s}\tau(R)|I|$, uniformly in $m$.

For the dimension assertion, take any finite prime set and let
$F$ be the product of its primes to their full limiting powers $E_p$.
For large $m$ one has $B_m=F(B_m/F)$ with coprime factors.
The preceding construction with these primes removed yields a
stationary process $\Pi^0$ of intensity $\Lambda/\tau(F)$, such that
conditionally in law
\[
                 \Pi=\sum_{d'\mid F}(\Pi^0+\log d'),
\]
where addition to a measure means translating every point. This follows
first for the finite Poisson constructions and then by passage to the
limit. The covariance formula for $\Pi^0$ has the same proof with
the deleted exponents set to zero, so its ratio weights are at most
$w(q)$. In particular, writing $Y_T=\Pi^0([-T,0])$, one has
\[
 \operatorname{Var}(Y_T\mid\mathcal E)
 \le \frac{\Lambda}{\tau(F)}\,T A(T).
\]
For almost every environment $Y_{T_j}/T_j$ thus converges in
conditional probability to $\Lambda/\tau(F)$. Pass to a further
subsequence with conditional almost sure convergence.
The expected mass from centers below $-T$ including all translates
is $(\Lambda/\tau(F))e^{-T}\sum_{d'\mid F}d'$. For every fixed
$0<\epsilon<1$ this mass is at most $e^{-(1-\epsilon)T}$ eventually
on the subsequence almost surely, by Markov and Borel--Cantelli.

Each remaining center at $z\le0$ contributes only values in
$e^z\Sp(F)$; discarding translates above zero cannot increase
the number of choices. Thus $\mathcal T$ is covered by at most
$(\#\Sp(F))^{Y_T}$ intervals of length $e^{-(1-\epsilon)T}$.
This proves the dimension bound with $\log\#\Sp(F)/\tau(F)$
in place of $\eta$, by letting $\epsilon$ decrease to zero.
Take all finite prime sets simultaneously. Eventually every $B_m$
contains the full powers of its primes. Moreover adjoining a fresh
prime at most squares the number of sums and doubles the divisor
count. For earlier $B_m$ the same normalized bound need not be
monotone when an old prime recurs. This proves the claim with the tail limit. In fact $\eta$ equals
the infimum over all such full factors $F$: every fixed $F$ divides
all sufficiently late $B_m$ with coprime cofactor, and each divisor
of the cofactor supplies at most $\#\Sp(F)$ choices.

If $\Lambda\eta<1$, the set has Lebesgue measure zero. Conditional
stationarity gives the same conclusion for sums bounded by any
positive integer, by scaling. The full set of positive convergent
subsums is therefore null. By Fubini and the same scaling invariance
the probability of containing any given positive number is zero.
\end{proof}
For instance, if $E_2=E_3=1$, take $F=6$: its four divisors yield
only thirteen distinct sums, so $\eta$ may be replaced in the upper
bound by $\log(13)/4<\log 2$. Even without any such coincidence
the test excludes $\Lambda<1/\log 2$.

\section{From the local process to the leading profile}\label{sec:finish}
For fixed $m,h$ as in \cref{ends}, let $\rho_t\to\rho\in[0,2]$.
First sample the two limiting count sequences of that lemma, then
the two environments and the conditional point process of
\cref{joint}. Denote the resulting law by $\Prob_{m,h,\rho}$.
This procedure gives the weak limit of $\Pi_t$ on
$\mathcal B_{m,h}$ under the mean-one law. Indeed the two arrays
from opposite ends (padded by zeros) and the least admissible $A$
are jointly tight. On a further subsequence one may couple them with
almost sure coordinate convergence by the Skorokhod representation
theorem. The finite counts are recovered from the arrays, and the
conditional law of the labels is unchanged. Along each such coupled
sequence \eqref{good} holds with a common, possibly random, bound.
Apply \cref{joint} pathwise and then bounded convergence.
The limiting kernel does not depend on the auxiliary bound $A$,
so there is no subsequence dependence.

For log-points $z$ of a locally finite point measure define
$\mathcal T$ as the set of sums of subsets of the numbers $e^z$
for $z\le0$, allowing infinite subsets when the full sum is finite.
For $\Pi$ this compact set is defined almost surely. Indeed, condition
on a good array: \eqref{cost} for one row gives a common expected
count bound on every interval of length one, independently of location.
This holds also in the limit by testing with continuous majorants.
Hence omitted terms $z<-B$ have expected total $O_A(e^{-B})$,
uniformly for the finite samples and in the limit. Omission changes
the sets in Hausdorff distance by at most that total. Truncation to
$[-B,0]$ is almost surely continuous at the limit. It follows that
\begin{equation}\label{setlaw}
 \mathcal T(\Pi_t)\ \Longrightarrow\ \mathcal T(\Pi)
\end{equation}
in the Hausdorff metric. Here each point is used
with its multiplicity.

For $0<\lambda<1$ the event of meeting $[\lambda,1]$ is a continuity
event, modulo null sets. To see this, allow all points and form the
set of nonnegative finite-valued subsums, including convergent
infinite sums. This set is closed on bounded intervals by the same
compactness argument; terms exceeding any chosen upper bound cannot
contribute there. Meeting $[\lambda,1]$ but not $(\lambda,1)$ forces
$\lambda$ or $1$ to be an endpoint of a complementary open interval.
There are only countably many such endpoints, and translating all log
points scales the set. Stationarity and Fubini give probability zero.
For one of the tests in \cref{profile}, let $g$ denote the
conditional mean of the finite test given the counts. For an interval
hit put
\[
 R_{m,h}(\rho)=\Prob_{m,h,\rho}
 \{\mathcal T(\Pi)\cap[\lambda,1]\ne\varnothing\}.
\]
For a count test use instead its limiting expectation with log windows
$(\log c_j,\log b_j]$. By the preceding continuity arguments
$\E_1[g\mid\mathcal B_{m,h}]\to R_{m,h}(\rho)$.
Write $V_{m,h}(\rho)=a_{m,h}R_{m,h}(\rho)$, using zero whenever
$m<\max(0,-h)$. Since consecutive barriers differ by the event
specifying the minimum exactly, the profile in the padding
coordinate is
\begin{equation}\label{eq:Q}
 Q_g(\rho)=\ell^{3/2} e^{-\delta B_{\rm M}}2^{-\delta\rho}
 \sum_{h\in\Z} \ell^{-h}
 \sum_{m\ge\max(0,-h)}
       \big(V_{m,h}(\rho)-V_{m-1,h}(\rho)\big).
\end{equation}

\begin{proof}[Proof of \cref{profile}]
Suppose the finite test is bounded by one in absolute value.
On any fixed endpoint and minimum, the likelihood ratio is
$2^{-k\delta}\ell^{-h}$. By \cref{ends} the normalized expectation
on that event converges to the corresponding summand in
\eqref{eq:Q}, including its prefactor, since
\[
            A(t)2^{-k\delta}k^{-3/2}
       \longrightarrow \ell^{3/2}e^{-\delta B_{\rm M}}2^{-\delta\rho}.
\]
To justify summing, every nonzero test requires some subset sum
in $[\lambda' t,t]$ for a fixed $\lambda'>0$: for a nonzero count
vector a single divisor suffices. Apply the uniform tail estimate
\eqref{eq:truncate} to this event. It gives absolute convergence
of \eqref{eq:Q} and $A(t)\E g\to Q_g(\rho)$ along every sequence
with $\rho_t\to\rho$. This step uses estimates on the differences
of the barrier events, not on two separately summed series.

The phases of $u$ approach every point of the circle, since $u$
is unbounded and its positive jumps tend to zero. Both choices of
$k$ give exactly the same unconditioned expectation, because only
unit labels are added. Hence every $\rho\in[0,2]$ is approached,
and $Q_g(\rho)=Q_g(\rho+1)$ for $0\le\rho\le1$ by applying the two
choices to the same sequence of targets. The sequential conclusion
also gives continuity: if $\rho_j\to\rho$, choose a target exceeding
$j$ whose padding and normalized expectation approximate $\rho_j$
and $Q_g(\rho_j)$ respectively within $1/j$. Apply the conclusion
at $\rho$ to these targets.

The desired profile is the periodic extension of $Q_g(-x\bmod 1)$.
Indeed $u=(K+B_{\rm M})/\ell+o(1)$ and the padding has phase $-u$.
Compactness gives the assertion for the full sequence. For interval
hits the profile is bounded away from zero by \cref{main}.
\end{proof}

\paragraph{A conditional count law.}
For each phase $\theta$ the conditional distribution of $Z_a(n,t)$
given $Z_a(n,t)>0$ has a limit in total variation along that phase.
Indeed use \cref{profile} with the indicators of individual
positive counts and of their union. The denominator after normalization
is bounded away from zero by \cref{mult}; the upper tail bound
gives tightness. If $\mathcal L_{a,\theta}$ denotes the limiting law,
then, uniformly in the phase and for all $v\ge1$,
\[
       \mathcal L_{a,\theta}([v,\infty))
                       \asymp_a (1+\log v)v^{-\omega}.
\]
For the lower bound take $B_0=1$ in \cref{mult} and then
let $t$ grow with $v$ fixed. In particular the positive moments of
this law are finite precisely for orders less than $\omega$.

\paragraph{The exact target.}
On each fixed limiting bridge the events of hitting $[\lambda,1]$
decrease to $1\in\mathcal T(\Pi)$ as $\lambda\uparrow1$, by compactness.
In \eqref{eq:Q} the difference at successive barriers is a positive
finite measure on the point process for nonnegative tests: it is
the weak limit of the measure restricted to the exact minimum,
multiplied by $k^{3/2}$. The summable domination for $\lambda\ge1/2$
therefore permits passage to this decreasing limit. Thus the infimum
on the right of \eqref{eq:strict} has a concrete interpretation:
it is the profile obtained by testing membership of $1$ in the
limiting set of sums. By \cref{correlation} only environments
with $\Lambda\eta\ge1$ enter that expression. Yet even this test
overcounts exact representations by a positive amount at every
phase. In the construction of \cref{sec:gap}, division by
$t$ makes the gap vanish, whereas the obstruction modulo $p$
remains decisive at the integer scale.

\end{document}